\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Centrally Symmetric Lattice Polytopes of Volume at Most 6 Without Triangular Two-Faces Satisfy Hadwiger's (1957) Illumination Conjecture},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\lin}{\operatorname{lin}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\bd}{\partial}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vertset}{\operatorname{vert}}

\title[Illumination of small lattice polytopes]{Centrally Symmetric Lattice Polytopes of Volume at Most 6 Without Triangular Two-Faces Satisfy Hadwiger's (1957) Illumination Conjecture}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25754638}{December 29, 2026, 13:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BNKJD.NBBNM}{mathpreprints.org/BNKJD.NBBNM}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hadwiger's illumination conjecture says that the boundary of every convex body in $\mathbb{R}^d$ can be illuminated by at most $2^d$ directions, and that only parallelotopes need all $2^d$. We prove it for centrally symmetric lattice polytopes of small volume without triangular two-faces. Let $P$ be an $n$-dimensional lattice polytope without triangular two-faces, and let $V(P)$ be its volume divided by the volume of a fundamental cell of the lattice. We show that $V(P)\ge 1$, that $V(P)\ge 3/2$ if $P$ is not a parallelotope, and that $V(P)\ge 3$ if in addition $P$ is centrally symmetric. These bounds are sharp in every dimension $n\ge 2$, and we determine all polytopes that attain the last two. It follows that a centrally symmetric $P$ satisfies the conjecture if $V(P)\le 6$, and also if $V(P)\le 12$ and all facets of $P$ are centrally symmetric. Now let $K$ be any centrally symmetric convex body, and let $Y$ be a finite set of boundary points of $K$ that is contained in a translate of a lattice $\Lambda$ of rank $r$. If no translate of $\Lambda$ has more than six points in the interior of $K$, then $2^r$ directions illuminate $Y$. The proof bounds from below the size of the sumsets $F+Y$, where $F$ consists of at most six interior points of $K$. We also prove a tiling theorem: a set of six points that spans a four-dimensional affine space tiles the group generated by its differences, by translations, if and only if it cannot be split into two triples with the same sum. Here the tilings need not be periodic. The conjecture remains open in general, also for lattice polytopes of larger volume.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/BNKJD.NBBNM}{mathpreprints.org/BNKJD.NBBNM} and \href{https://github.com/david44hello/paper_hadwiger_illumination_lattice_polytopes/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 13:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25754638}{doi:10.5281/zenodo.25754638} (latest \href{https://doi.org/10.5281/zenodo.25754637}{25754637}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_lattice_polytopes/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hadwiger_illumination_lattice_polytopes/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

A \emph{convex body} $K\subset\R^d$ ($d\ge 1$) is a compact convex set with
nonempty interior $U=\intr(K)$. A nonzero vector $v\in\R^d$
\emph{illuminates} (or \emph{serves}) a boundary point $z\in\bd K$ if
$z+\varepsilon v\in U$ for some $\varepsilon>0$. The \emph{illumination
number} $I(K)$ is the least number of nonzero directions that together
illuminate every point of $\bd K$. For a finite subset $Y\subset\bd K$ we write
$m(Y)$ for the least number of directions illuminating $Y$, with
$m(\emptyset)=0$. Hadwiger's illumination conjecture asserts that
$I(K)\le 2^d$, with equality precisely when $K$ is a parallelotope, that is,
an affine image of $[0,1]^d$. Hadwiger~\cite{Hadwiger1957} asked the question
in 1957 for coverings by translates of the interior, Gohberg and
Markus~\cite{GohbergMarkus1960} stated the conjecture for coverings by smaller
homothetic copies, and Boltyanski~\cite{Boltyanski1960} proved that the least
number of such copies equals $I(K)$. The case $d=1$ is immediate,
Levi~\cite{Levi1955} settled $d=2$, and Aiger, Har-Peled and
\v{Z}u\v{z}i\'c~\cite{AHZ} proved the bound $8$ for $d=3$. In every dimension
Gorodzha~\cite{Gorodzha} proved the sharp bound $2^d$, with its equality case,
for fractional illumination, and Korsky~\cite{Korsky} proved
$I(K)\le Cd\,2^d$ with an absolute constant $C$.

This paper studies the conjecture through lattices. We first prove sharp lower
bounds for the volume of lattice polytopes without triangular two-faces. They
imply the conjecture for centrally symmetric lattice polytopes of small volume
without triangular two-faces.
We then turn to arbitrary convex bodies and to finite sets of boundary points
that lie in a translate of a lattice with few points in the interior. The two
parts are connected: if the body is centrally symmetric, the lattice has at most
five points in the interior, and $2^d$ directions are needed, then the body itself
must be a lattice polytope of small volume, and the first part applies to it.

\subsection*{Lattice polytopes of small volume}

A \emph{lattice $n$-polytope} $P$ is an $n$-dimensional polytope whose
vertices, after one of them has been translated to the origin, lie in a lattice
$\Lambda$ of rank $n$ in $\aff(P)$. We write $\vertset(P)$ for its set of
vertices and
\[
  V(P) = \frac{\vol_n(P)}{\covol(\Lambda)}
\]
for its volume in units of a fundamental cell of $\Lambda$, with \emph{no}
factorial factor (and $V(\text{point})=1$). On every face $G$ of $P$, we
use the induced lattice in $\lin(G-G)$, the linear span of $G-G$, and in any
projection along a lattice subspace we use the quotient lattice. We say that
$P$ has \emph{no triangular $2$-face} if every $2$-dimensional face of $P$
(taking $P$ itself when $n=2$) has at least four vertices. Blind and
Blind~\cite{Blind} studied the numbers of faces of such polytopes. Here we study
their volume.

\begin{theorem}[Sharp lower lattice volumes]\label{thm:volumes}
Let $P$ be a lattice $n$-polytope ($n\ge 1$) with no triangular $2$-face.
\begin{enumerate}
\item[(a)] $V(P)\ge 1$.
\item[(b)] If $P$ is not a parallelotope, then $V(P)\ge 3/2$. For
  $n\ge 2$, equality $V(P)=3/2$ holds if and only if, up to lattice
  coordinates and translation,
  \[
    P = T\times[0,1]^{n-2}, \qquad T = \conv\{(0,0),(2,0),(1,1),(0,1)\}.
  \]
\item[(c)] If $P$ has a $2$-face with at least five vertices, then
  $V(P)>2$.
\item[(d)] If $P$ is centrally symmetric and not a parallelotope, then
  $V(P)\ge 3$, with equality if and only if, up to lattice coordinates
  and translation,
  \[
    P = H\times[0,1]^{n-2}, \qquad H = [0,(1,0)] + [0,(0,1)] + [0,(1,1)].
  \]
\end{enumerate}
\end{theorem}

The constants $3/2$ and $3$ are sharp in every dimension $n\ge 2$. No
symmetry is needed in~(a)--(c). The theorem gives lower bounds for the volumes
of the facets of $P$. If $P$ is centrally symmetric, then $V(P)$ is at least
the volume of a facet times the lattice width of $P$ in the direction of this
facet. So a small volume leaves few possible heights of the vertices over such a
facet, and we obtain the following theorem.

\begin{theorem}[Illumination of small-volume lattice polytopes]\label{thm:small-vol-illum}
Let $P$ be a centrally symmetric lattice $n$-polytope ($n\ge 1$) with no
triangular $2$-face. Then $I(P)\le 2^n$, with equality precisely when $P$
is a parallelotope, in each of the following cases:
\begin{enumerate}
\item[(a)] $V(P)\le 6$;
\item[(b)] $V(P)\le 8$ and every $2$-face of $P$ is a parallelogram or
  has at least five vertices (in particular, whenever $V(P)\le 8$ and
  $P$ is vertex-generated, $P+\vertset(P)=2P$);
\item[(c)] $V(P)\le 12$ and every facet of $P$ is centrally symmetric.
\end{enumerate}
\end{theorem}

In~\cite{FewLevels} we proved the conjecture for all polytopes without
triangular $2$-faces for which the distances of the vertices to each facet
hyperplane take at most four values. Theorem~\ref{thm:small-vol-illum} is not a
special case, because facets that contain only parallelograms as $2$-faces may
have more than four vertex heights here. For example, let $O$ be the octagon that is
the sum of the four segments from the origin to $(1,0)$, $(1,1)$, $(0,1)$ and
$(-1,2)$, and let $P=O\times[0,1]$. All facets of $P$ are centrally symmetric and
$V(P)=9$, so~(c) applies, but the vertices have the five heights $0,1,2,3,4$ over
the facet $([0,1]\times\{0\})\times[0,1]$. We therefore prove a local version
(Lemma~\ref{lem:local-four}), which restricts the heights only over facets that
contain a $2$-face other than a parallelogram, and which has an additional
condition when there are four of them. It rests on a height descent
(Lemma~\ref{lem:height-descent}) that sharpens a dimension bound
of~\cite{FewLevels}. All proofs are included here.

\subsection*{Envelopes of translates and lattice cosets}

For a Borel probability measure $\mu$ on $U$ (extended by zero outside
$U$) and a finite subset $Y\subset\bd K$, let $\mu_y=(\tau_y)_*\mu$ be
the translate of $\mu$ by $y\in Y$, and define the \emph{translate
envelope mass}
\[
  V_\mu(Y) = \Bigl(\bigvee_{y\in Y} \mu_y\Bigr)(\R^d)
           = \inf\bigl\{\nu(\R^d) : \nu\ge 0 \text{ Borel},\; \nu\ge\mu_y\;\forall y\in Y\bigr\},
\]
with $V_\mu(\emptyset)=0$. When $\mu$ is normalized Lebesgue measure on
$U$, we have $V_\mu(Y)=\vol(U+Y)/\vol(U)\le 2^d$ because $U+y\subset 2K$
for all $y\in\bd K$. Consequently, if $V_\mu(Y)\ge m(Y)$ then
$m(Y)\le 2^d$. Schejter~\cite[Lemma~3]{Schejter} used the volume of a union of three
translates in this way for sets of at most $2^d+1$ boundary points, and the comparison
was developed in~\cite{NoTriple,CommonVertex} for sets
$Y$ in which few points can be illuminated together. When $Y$ lies in a coset of
a discrete lattice $\Lambda\subset\R^d$, it reduces to the
inequalities $|F+Y|\ge |F|\,m(Y)$ for the finite subsets
$F\subset(t+\Lambda)\cap U$.
The next theorem makes this exact.

Let $Y\subset\bd K$ be
finite and nonempty, and let $Q\subset Y$ (possibly empty). Suppose $Y$
lies in a coset of a discrete additive subgroup $\Lambda\subset\R^d$ of
rank $r\le d$. A polytope $K$ is \emph{$N$-rational on $Y$} (for a
positive integer $N$) if
every normalized facet slack $g$ of $K$, that is, every affine function $g$
that vanishes on a facet and satisfies $\min_K g=0$ and $\max_K g=1$, has values
$g(y)\in\frac{1}{N}\Z$ for all $y\in Y$. In this case the group
$\Lambda=\langle Y-Y\rangle$ generated by the differences is automatically
discrete and $|(t+\Lambda)\cap U|\le N^d$ for every $t\in\R^d$.

\begin{theorem}[Coset-superlevel decomposition and strictness]\label{thm:coset-strict}
Let $K\subset\R^d$ be a convex body with interior $U$, let
$Q\subset Y\subset\bd K$ be finite with $Y$ nonempty and contained in a
coset of a discrete lattice $\Lambda\subset\R^d$ of rank $r\le d$.
\begin{enumerate}
\item[(a)] Fix a Borel fundamental domain $D=[0,1)^r\times\R^{d-r}$ for
  $\R^d/\Lambda$ (in a basis extending a $\Z$-basis of $\Lambda$). For
  every Borel probability measure $\mu$ on $U$, there exist a Borel
  probability measure $\sigma$ on $D$ and measurable families of finite
  coset subsets $F_\lambda(x)\subset(x+\Lambda)\cap U$ ($x\in D$,
  $\lambda\in(0,1)$) such that for every $c\in\R$ and every Borel
  $O\subset U$,
  \begin{align*}
    V_\mu(Y)-V_\mu(Q)-c &= \int_D\int_0^1 \Bigl(|F_\lambda(x)+Y|-|F_\lambda(x)+Q|-c|F_\lambda(x)|\Bigr)\,d\lambda\,d\sigma(x), \\
    \mu(O) &= \int_D\int_0^1 |F_\lambda(x)\cap O|\,d\lambda\,d\sigma(x).
  \end{align*}
\item[(b)] Suppose now that $K$ is an $N$-rational polytope on $Y$ and
  $\Lambda=\langle Y-Y\rangle$. Set
  \[
    c = \min\left\{\frac{|F+Y|-|F+Q|}{|F|} : t\in U,\; \emptyset\ne F\subset(t+\Lambda)\cap U\right\} = \frac{p}{q}
  \]
  in lowest terms ($1\le q\le N^d$). Then $V_\mu(Y)-V_\mu(Q)\ge c$ for
  every Borel probability $\mu$ on $U$, with equality attained by the
  uniform atomic probability measure on any minimizing subset $F^*$.
\item[(c)] Under the hypotheses of~(b), the following are equivalent:
  \begin{enumerate}
  \item[(i)] $V_\mu(Y)-V_\mu(Q)>c$ for every Borel probability $\mu$ on
    $U$ with $\supp(\mu)=K$;
  \item[(ii)] there exists a nonempty open $O\subset U$ such that every
    $t\in O$ and every finite $F\subset(t+\Lambda)\cap U$ containing $t$
    satisfy $|F+Y|-|F+Q|>c|F|$;
  \item[(iii)] there exists $t_0\in U$ with $(t_0+\Lambda)\cap\bd K=\emptyset$
    such that every finite $F\subset(t_0+\Lambda)\cap U$ containing $t_0$
    satisfies $|F+Y|-|F+Q|>c|F|$.
  \end{enumerate}
  Whenever~(ii) holds on $O$, every Borel probability $\mu$ on $U$
  satisfies the quantitative bound $V_\mu(Y)-V_\mu(Q)\ge c+\mu(O)/(qN^d)$.
\item[(d)] Under the hypotheses of~(b), $V_\mu(Y)-V_\mu(Q)>c$ holds for
  every Borel probability $\mu$ equivalent to Lebesgue measure on $U$ if
  and only if it holds for uniform Lebesgue measure $\lambda_U$, if and
  only if there exists $t_0\in U$ with $(t_0+\Lambda)\cap\bd K=\emptyset$
  whose full coset $F_0=(t_0+\Lambda)\cap U$ satisfies
  $|F_0+Y|-|F_0+Q|>c|F_0|$.
\end{enumerate}
\end{theorem}

\subsection*{Sumsets with few interior points}

Motivated by Theorem~\ref{thm:coset-strict}(a), we next study the
inequality $|F+Y|\ge |F|\,m(Y)$ for small sets
$F\subset U$. The points of $Y$ are also called \emph{labels}, and the
illuminating directions \emph{lights}. We say that $F$ satisfies the \emph{reflection hypothesis}
in $K$, or that $F$ is \emph{reflected}, if there exists $p\in\R^d$ with $p-F\subset U$. This is automatic
when $K$ is centrally symmetric about a point $o$: take $p=2o$. A finite
subset $S$ of an abelian group $\Gamma$ \emph{tiles} $\Gamma$ if there
exists $B\subseteq\Gamma$ such that every $\gamma\in\Gamma$ has a unique
representation $\gamma=s+b$ with $s\in S$ and $b\in B$. The \emph{overlap
graph} on $Y$ joins two distinct points $y,z\in Y$ if $F+y$ and $F+z$ have a
common point, and its connected components are the \emph{overlap components}
of $Y$.

\begin{theorem}[Finite-input sumsets, six-point tilings, and local tests]\label{thm:finite-inputs}
Let $K\subset\R^d$ be a convex body with interior $U$, let
$Y\subset\bd K$ be finite, and let $F\subset U$ be finite. Then
$|F+Y|\ge |F|\,m(Y)$ holds in each of the following cases:
\begin{enumerate}
\item[(a)] $F$ is collinear (of arbitrary finite cardinality), or
  $F$ has affine dimension at most $2$ and $|F|\le 6$ (with no
  reflection hypothesis). In particular, the sum of any six planar points
  and the vertices of a convex hexagon has at least $18$ elements.
\item[(b)] $|F|\le 5$ and $F$ satisfies the reflection hypothesis in $K$.
\item[(c)] $|F|=6$, $F$ satisfies the reflection hypothesis in $K$, and
  $F$ has affine dimension $5$, or affine dimension $4$ outside the
  \emph{balanced-triangles} class
  \begin{equation}\label{eq:balanced-tri}
    a_1+a_2+a_3 = b_1+b_2+b_3, \qquad F=\{a_1,a_2,a_3,b_1,b_2,b_3\}.
  \end{equation}
  Moreover, for any six-point set $F$ of affine dimension $4$ in a real
  vector space, translating one point to zero yields a tile of
  $\Gamma=\langle F-F\rangle$ if and only if $F$ is \emph{not} affinely
  equivalent to~\eqref{eq:balanced-tri} (the ``only if'' part holds for
  arbitrary, possibly nonperiodic complements; see
  Theorem~\ref{thm:balanced-nontile}, which needs no assumption on the dimension).
\item[(d)] $|F|=6$ and $F$ satisfies the reflection hypothesis, and:
  \begin{enumerate}
  \item[(i)] all nonzero ordered differences in $F$ are distinct and
    there exists a bijection $c:F\to\Z/6\Z$ preserving all relations
    $f_1+\dots+f_\ell=g_1+\dots+g_\ell$ ($f_i,g_i\in F$) of length
    $\ell\le 23$ (any failure of $|F+Y|\ge 6m(Y)$ with distinct
    differences already occurs on a subfamily of at most $41$ labels
    requiring at most $21$ lights); or
  \item[(ii)] $F$ is of balanced-triangles type~\eqref{eq:balanced-tri}
    of affine dimension $4$, and on each overlap component of $Y$ one of
    the fifteen hereditary paired-coloring tests of
    Theorem~\ref{thm:paired-colors} succeeds.
  \end{enumerate}
\end{enumerate}
\end{theorem}

The six-point tiling theorem in~(c) is proved by explicit homomorphisms onto
cyclic groups in one direction. In the other direction we use fifth powers of
the translation operators. The fifteen tests in~(d)(ii) are sufficient conditions
that can be checked for each overlap component. Each test splits the six points into
three pairs. In six of the tests every pair contains one $a_i$ and one $b_j$, and the
test asks that a certain graph on $F+Y$ has no odd cycle. In the other nine, only one
pair is of this kind, and the test is a condition on the image of $Y$ in a quotient
group isomorphic to $\Z\oplus\Z/2\Z$.

\subsection*{Lattice sections with at most six points}

We combine Theorem~\ref{thm:finite-inputs} with two
estimates for a six-point set $F\subset U$ with the reflection hypothesis and a
nonempty finite set $Y\subset\bd K$. The first says that $|F+Y|\le 48$ implies
$m(Y)\le 8$, and the second is the inequality
$3|F+Y|>17\,m(Y)$ if distinct translates $F+y$ and $F+z$ always have at most one
common point.

In part~(c) of the next theorem, the \emph{compatibility graph} on a finite set
$Z\subset\bd K$ joins two distinct points if one direction illuminates both. Its
connected components are the \emph{compatibility components}. Such a component is
\emph{nontrivial} if it has at least two points. The \emph{rank} of a component $C$
is the rank of the group $\Gamma_C$ generated by $C-C$, and an \emph{open
$\Gamma_C$-section} is a set of the form $(t+\Gamma_C)\cap U$. For $|F|=6$ we say that $F$ has
a \emph{deficit} on $C$ if $|F+C|<6\,m(C)$. The set $Z$ is \emph{critical}
if $m(Z\setminus\{z\})<m(Z)$ for every $z\in Z$.

\begin{theorem}[Lattice sections up to size six]\label{thm:lattice-six}
Let $K\subset\R^d$ be a convex body with interior $U$, let
$Y\subset\bd K$ be a nonempty finite set contained in a coset of a
discrete lattice $\Lambda\subset\R^d$ of rank $r\le d$, and let
$M=\max_{t\in\R^d}|(t+\Lambda)\cap U|$.
\begin{enumerate}
\item[(a)] If $M\le 6$ and at least one maximal section
  $F=(t+\Lambda)\cap U$ (of size $M$) satisfies the reflection hypothesis
  in $K$ (automatic when $K$ is centrally symmetric), then
  \[
    m(Y) \le 2^r \le 2^d.
  \]
  The proof uses two lattice-free estimates for any reflected
  six-point $F\subset U$: $|F+Y|\le 48\implies m(Y)\le 8$, and if
  $|(F+y)\cap(F+z)|\le 1$ for all distinct $y,z\in Y$ then
  $3|F+Y|>17\,m(Y)$.
\item[(b)] If $K$ is centrally symmetric and $M\le 5$, then
  $V_\mu(Y)\ge m(Y)$ for every Borel probability $\mu$ on $U$, and
  $m(Y)=2^d$ if and only if $K$ is a parallelotope and
  $\vertset(K)\subseteq Y$. Without central symmetry, $V_\mu(Y)\ge m(Y)$
  still holds for every Borel probability $\mu$ on $U$ whenever $M\le 3$,
  or whenever $M\le 6$ and every open section $(t+\Lambda)\cap U$ has
  affine dimension at most $2$.
\item[(c)] Suppose $K$ is centrally symmetric, $M=6$, and $m(Y)=2^d$
  (so $r=d$). Let $Z\subseteq Y$ be a critical subset preserving
  $m(Z)=2^d$, and consider the compatibility graph on $Z$ (joining labels
  sharing a common illuminating direction). Call a maximal section $F$
  \emph{good} if $|F+B|\ge 6m(B)$ for every $B\subseteq Z$, and set
  $\Gamma_S=\langle S-S\rangle$. Then:
  \begin{enumerate}
  \item[(i)] for every maximal $F$ and every nontrivial compatibility
    component $C$ of $Z$, if $\Gamma_F\nsubseteq\Gamma_C$ then
    $|F+C|>6m(C)$; in particular, $|F+Z|<6m(Z)$ implies a deficit on
    some nontrivial component $C$ with $\Gamma_F\subseteq\Gamma_C$;
  \item[(ii)] for every good maximal $G$ and every nontrivial component
    $C$, $\Gamma_C=\Gamma_G$; if both exist, then $\Gamma_F\subseteq\Gamma_G$
    for every maximal $F$ (with equality for all good ones);
  \item[(iii)] unless $K$ is a parallelotope with $\vertset(K)\subseteq Y$,
    there exists a maximal section $F$ with $|F+Z|<6m(Z)$, which must
    have affine dimension $3$ or be balanced triangles of affine
    dimension $4$, and some compatibility component $C$ has rank at least
    $3$ with an open $\Gamma_C$-section of size $6$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

The equality case in~(b) goes back to lattice polytopes. If $m(Y)=2^d$,
we pass to $Z=\vertset(\conv Y)$, which satisfies $m(Z)=m(Y)$. Then the
translates of $K$ by $\Lambda$ cover almost every point exactly $M$ times, and
$K+Z=2K$. (Multiple tilings of this kind by translates of a polytope were studied by
Gravin, Robins and Shiryaev~\cite{GRS}.) So every extreme point of $K$ lies in $Z$, and $K$ is, after a
translation, a lattice polytope without triangular $2$-faces of volume
$V(K)=M$, to which Theorem~\ref{thm:small-vol-illum} applies.

\subsection*{What remains open}
Hadwiger's conjecture remains open in general, and also for centrally symmetric
lattice polytopes that have triangular $2$-faces or larger volume. For $M=6$ we do not know whether
$|F+Y|\ge 6\,m(Y)$ holds for all six-point sets $F$ with the reflection
hypothesis that have affine dimension three, or that consist of balanced
triangles. A proof in these two cases would remove the exceptions in
Theorem~\ref{thm:lattice-six}(c)(iii).

\subsection*{Tools and organization}
The proofs are self-contained apart from classical convex geometry (the
Brunn--Minkowski inequality with its equality case) and two theorems on
hypergraphs, by Henning and Yeo~\cite{HenningYeo2018} on transversals of linear
$4$-uniform hypergraphs and by Stehl\'ik~\cite{Stehlik2006} on $\tau$-critical
hypergraphs.
Section~\ref{sec:prelim} contains
the polytope tools: zonotopes, planar
polygons, height descent, first-layer transfer, and local
four-height illumination. Section~\ref{sec:volumes} proves
Theorems~\ref{thm:volumes} and~\ref{thm:small-vol-illum}.
Section~\ref{sec:coset} proves Theorem~\ref{thm:coset-strict}.
Section~\ref{sec:tilings} proves Theorem~\ref{thm:finite-inputs}(a)--(c),
including the classification of six-point tilings in affine
dimension four. Section~\ref{sec:local} proves
Theorem~\ref{thm:finite-inputs}(d). Section~\ref{sec:lattice-six} proves
Theorem~\ref{thm:lattice-six}.

\section{Polytope preliminaries, height descent, and local four-height illumination}\label{sec:prelim}

In this section we assemble five elementary, self-contained
lemmas needed for the later sections. The first one reduces illumination
problems to vertices.

\begin{lemma}[Reduction to vertices]\label{lem:vertex-reduction}
Let $K\subset\R^d$ be a convex body and let $Y\subset\bd K$ be finite and
nonempty. Then $m(\vertset(\conv Y))=m(Y)$. In particular, every critical
finite set $Y\subset\bd K$ is in convex position, that is,
$Y=\vertset(\conv Y)$. If $P$ is a polytope, then $I(P)=m(\vertset(P))$.
\end{lemma}

\begin{proof}
Let $U=\intr(K)$, and suppose that $v$ illuminates $x\in\bd K$, say
$x+\varepsilon v\in U$. Let $y=\lambda x+(1-\lambda)w\in\bd K$ with
$0<\lambda\le 1$ and $w\in K$. Then
$y+\lambda\varepsilon v=\lambda(x+\varepsilon v)+(1-\lambda)w\in U$, so $v$
illuminates $y$. Every point of $Y$ is a convex combination of points of
$\vertset(\conv Y)\subseteq Y$, at least one of them with positive weight.
So directions that illuminate $\vertset(\conv Y)$ illuminate $Y$, and the
first claim follows. If $Y$ is critical, no proper subset $Z$ of $Y$ has
$m(Z)=m(Y)$, which gives the second claim. For a polytope, the same argument
applies to every boundary point and the set $\vertset(P)$.
\end{proof}

For finite sets $F\subset U$ and $Y\subset\bd K$ recall the overlap graph on
$Y$, which joins $y\ne z$ if $F+y$ and $F+z$ have a common point, and the
compatibility graph, which joins $y\ne z$ if one direction illuminates both.
If $p-F\subset U$ and $x\in(F+y)\cap(F+z)$, then $y+(p-x)=p-(x-y)\in p-F\subset U$, and
likewise for $z$, so the direction $p-x$ illuminates both points. Thus, under
the reflection hypothesis, the overlap graph is contained in the compatibility
graph.

\begin{lemma}[Zonotopes from centrally symmetric $2$-faces]\label{lem:zonotope}
Let $P$ be a $d$-polytope ($d\ge 1$) all of whose $2$-faces are centrally
symmetric (counting $P$ itself when $d=2$).
\begin{enumerate}
\item[(a)] Up to translation, $P$ is a Minkowski sum $\sum_{i=1}^k [0,e_i]$
  of segments, one vector $e_i$ for each unoriented edge direction of $P$.
\item[(b)] If every facet slack of $P$ takes at most two values on
  $\vertset(P)$, then $P$ is a parallelotope.
\item[(c)] If $P$ is a lattice $d$-polytope and not a parallelotope, then
  $V(P)\ge 3$, with equality if and only if, up to lattice coordinates
  and translation, $P=H\times[0,1]^{d-2}$ where
  $H=[0,(1,0)]+[0,(0,1)]+[0,(1,1)]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $d=1$ this is immediate. For $d\ge 2$, fix an edge of $P$ with
displacement vector $e$ and project along $\R e$. The edge projects to a
vertex of the image (by exposure) and is the full fiber over that vertex.
Over any adjacent vertex of the projection, the preimage of the joining
projected edge is a $2$-face of $P$, whose two sides over the endpoints
are opposite parallel edges and hence translates of one another by
central symmetry. Connectivity of the $1$-skeleton of the projection
propagates this to every vertex fiber, so every edge of $P$ parallel to
$e$ has the same length and forms a full vertex fiber in that projection.

Pick one vector $e_i$ per unoriented edge direction of $P$ ($1\le i\le k$).
Away from the hyperplanes $e_i^\perp\subset(\R^d)^*$, a linear
functional $f$ exposes a unique vertex $v(f)$ of $P$, constant on each
open chamber. At a generic crossing of a single wall $e_i^\perp$ (from
$f(e_i)<0$ to $f(e_i)>0$), $f$ descends to the projection along $e_i$ and
exposes a single projected vertex (as every edge in the maximizing face is
parallel to $e_i$), whose full fiber is a translate of $[0,e_i]$; thus
$v(f)$ jumps by exactly $e_i$. The exposed vertex of the zonotope
$Z=\sum_{i=1}^k [0,e_i]$ has the exact same jump $e_i$ across $e_i^\perp$.
Any two open chambers can be connected by a piecewise linear path
crossing one wall at a time (avoiding codimension-$2$ wall intersections
by perturbation), so $v(f)$ and the exposed vertex of $Z$ differ by a
fixed translation across all chambers. Since every vertex is exposed by a
generic functional, $P$ is a translate of $Z$.

(b) Choose a basis $e_1,\dots,e_d$ among the edge vectors. For each
coordinate functional $f_j$ of this basis ($f_j(e_j)=1$, $f_j(e_l)=0$ for
$l\ne j$ in $\{1,\dots,d\}$), the maximizing face is a facet because the
other $d-1$ basis segments lie in its kernel. Suppose there were an extra
generator $e_m$ ($m>d$) with $f_j(e_m)\ne 0$. Choose a small generic
functional $g$ and follow the segment $f_t=(1-t)(f_j+g)+t(-f_j+g)$ for
$t\in[0,1]$. Every generator with $f_j(e_i)=0$ keeps constant sign along
$f_t$, whereas each of the $r\ge 2$ generators with $f_j(e_i)\ne 0$
changes sign once, at distinct times since the generators are pairwise
nonparallel and $g$ is generic. Each sign change strictly decreases $f_j$
at the exposed vertex by $|f_j(e_i)|$, producing at least $r+1\ge 3$
distinct vertex values of $f_j$, a contradiction. Thus $k=d$ and $P$ is a
parallelotope.

(c) Choose a basis $e_1,\dots,e_d$ among the lattice edge vectors of $P$.
Since $P$ is not a parallelotope, there is an additional lattice edge
vector $v=\sum_{i=1}^d c_i e_i$. Let $D=|\det(e_1,\dots,e_d)|\ge 1$ be
the lattice index of the basis. Sweeping the basis parallelotope
$B_0=\sum_{i=1}^d [0,e_i]$ along $[0,v]$ adds $d$ prisms over the
outward-facing facets of $B_0$ (disjoint up to null sets by unique first
contact along the sweep direction), each of volume $D|c_i|$. Hence
\[
  V(P) \ge V(B_0 + [0,v]) = D\Bigl(1 + \sum_{i=1}^d |c_i|\Bigr).
\]
By Cramer's rule, each $D|c_i|$ is a nonnegative integer (the absolute
lattice determinant obtained by replacing $e_i$ with $v$). Because $v$ is
not parallel to any $e_i$, at least two coefficients $c_i$ are nonzero,
so $D\sum_{i=1}^d |c_i|\ge 2$ and $V(P)\ge D+2\ge 3$. Equality $V(P)=3$
forces $D=1$ (so $e_1,\dots,e_d$ is a $\Z$-basis of the lattice), no
further generators (adding a nonzero segment to a full-dimensional body
strictly increases volume), and exactly two nonzero $c_i$, both $\pm 1$.
After sign changes of basis vectors and translation, this is
$H\times[0,1]^{d-2}$.
\end{proof}

\begin{lemma}[Planar polygon illumination and vertex-generated quadrilaterals]\label{lem:planar-poly}
Let $P\subset\R^2$ be a convex polygon.
\begin{enumerate}
\item[(a)] $I(P)\le 3$ unless $P$ is a parallelogram (for which $I(P)=4$).
\item[(b)] If $P$ is a convex quadrilateral satisfying
  $P+\vertset(P)=2P$, then $P$ is a parallelogram.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At each vertex of $P$, take the closed circular arc of outward unit
normals in $S^1$; these arcs partition $S^1$ up to shared endpoints and
each has length strictly less than $\pi$. Repeatedly merge two adjacent
groups of consecutive arcs whenever their combined length is strictly
less than $\pi$. At termination, if at least four groups remain, summing
the adjacent pair bounds $\ge\pi$ yields $2\pi\ge m\pi/2$ where $m$ is
the number of groups, forcing $m=4$ and every adjacent pair sum equal to
$\pi$. If any group contains at least two original arcs, split it into
two nonempty consecutive parts and attach each part to its neighboring
group; each enlarged neighbor now has length strictly less than $\pi$,
leaving three groups. Otherwise there were four original arcs with all
adjacent sums $\pi$, so opposite edges are parallel and $P$ is a
parallelogram. When at most three groups remain, each group has length
$<\pi$ and the negative of its angular bisector illuminates every vertex
in that group. Conversely, the four vertices of a parallelogram are
pairwise antipodal, so $I(P)=4$.

(b) The four translates $P+v$ ($v\in\vertset(P)$) cover $2P$ and the sum
of their areas equals $4\vol_2(P)=\vol_2(2P)$. Hence their interiors are
pairwise disjoint, so by convex separation every pair of vertices is
antipodal. Thus $I(P)=4$, and~(a) forces $P$ to be a parallelogram.
\end{proof}

\begin{lemma}[Height descent and first-layer transfer]\label{lem:height-descent}
Let $P$ be an $n$-polytope ($n\ge 1$) with no triangular $2$-face, and
let $H:\R^n\to\R$ be a nonconstant affine function with minimum value $0$
on $P$, attained on the face $A=\{x\in P : H(x)=0\}$. Let $b>0$ be the
least strictly positive value of $H$ on $\vertset(P)$.
\begin{enumerate}
\item[(a)] Every vertex $x\in\vertset(P)$ with $H(x)=b$ has a unique
  descending edge $[x,u]$ (necessarily with $u\in A$), and its tangent
  cone $T_x=\{\lambda(y-x):\lambda\ge 0,\;y\in P\}$ satisfies
  $A-u\subseteq T_x$.
\item[(b)] If $H$ is integer-valued on $\vertset(P)$ with maximum $w$,
  then there exists a face $L$ of $P$ on which $H$ takes a constant
  value $h$ such that
  \[
    \dim L \ge n-h \ge n-w, \qquad \lin(L-L)\subseteq\lin(A-A).
  \]
  More generally, for any real affine $H$ taking at most $m+1$ distinct
  values on $\vertset(P)$, there exists a face $L$ on which $H$ is
  constant with $\dim L\ge n-m$ and $\lin(L-L)\subseteq\lin(A-A)$.
\item[(c)] Suppose $A=B$ is a facet of $P$, and let
  $C=\{x\in P : H(x)=H_{\max}\}$ be the maximizing face of $H$ on $P$
  (where $H_{\max}=\max_{x\in P} H(x)$). If $b<H_{\max}$, then any
  relative illuminating cover of $B$ in $\aff(B)$ illuminates every
  vertex $x$ with $H(x)=b$ in $P$, and after a small common tilt into
  $\intr(P)$ illuminates both $B$ and all vertices at height $b$. In
  particular, with the convention $I(\text{point})=1$, if $H$ takes at
  most three values on $\vertset(P)$, or four values with $C$ also a
  facet, then $I(P)\le I(B)+I(C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $H(x)=b>0$, the incident edge vectors at $x$ generate $T_x$, so
at least one edge descends from $x$; by minimality of $b$, every
descending edge ends in $A$. Cut $P$ near $x$ by a transverse hyperplane
to form a vertex figure $Q_x$, on which $H-b$ is affine. Every vertex of
$Q_x$ with $H-b<0$ can follow a strictly decreasing edge path in $Q_x$ to
the minimum face of $H-b$ on $Q_x$, whose $1$-skeleton is connected.
Hence the vertices of $Q_x$ corresponding to descending edges at $x$
induce a connected subgraph. Two adjacent descending edges $[x,u_1]$ and
$[x,u_2]$ would lie in a $2$-face of $P$ meeting $A$ in the segment
$[u_1,u_2]$, yielding a triangle $xu_1u_2$, excluded by hypothesis. Thus
the descending edge $[x,u]$ is unique.

For any $y\in A$, write $y-x=\sum_i \lambda_i(v_i-x)$ as a nonnegative
combination of incident edge vectors at $x$, with $v_1=u$. Evaluating
$H(y)-H(x)=-b$ gives $-b=-\lambda_1 b+\sum_{i\ge 2}\lambda_i(H(v_i)-b)\ge
-\lambda_1 b$, so $\lambda_1\ge 1$. Subtracting $u-x$ yields
$y-u=(\lambda_1-1)(u-x)+\sum_{i\ge 2}\lambda_i(v_i-x)\in T_x$.

(b) We construct a descending chain of faces $P=P_0\supset P_1\supset\dots
\supset P_\ell=L$ with $\dim P_j=n-j$, strictly increasing minima
$0=m_0<m_1<\dots<m_\ell=h$ of $H$ on $P_j$, and direction-space inclusion
$\lin(A_j-A_j)\subseteq\lin(A-A)$ for the minimizing face $A_j$ of $H$ on
$P_j$. Given $P_j$ on which $H$ is nonconstant, subtract $m_j$ so the
minimum is $0$ on $A_j$, and pick a vertex $x\in P_j$ at the least
positive height $b_j>0$ with unique descending edge $[x,u]$ ($u\in A_j$). Choose a
facet $P_{j+1}$ of $P_j$ containing $x$ and missing $u$. Its outward
functional $g$ on $P_j$ vanishes at $x$ and is strictly negative at $u$;
since $A_j-u\subseteq T_x(P_j)$ by~(a), we have $g(y)\le g(u)<0$ for
every $y\in A_j$, so $P_{j+1}$ misses $A_j$ completely. Hence the
minimizing face $A_{j+1}$ of $H$ on $P_{j+1}$ has height $m_{j+1}=m_j+b_j$.

We claim every edge $[x_1,x_2]$ of $A_{j+1}$ is parallel to
$\lin(A_j-A_j)$. Otherwise, within the annihilator of $x_2-x_1$ we can
perturb an exposing functional of $[x_1,x_2]$ on $P_j$ to a linear
functional $f$ exposing $[x_1,x_2]$ and attaining a unique maximum $t$ on
$A_j$ (at some vertex $w_0\in A_j$). Let $s=f(x_1)=f(x_2)>t$ (since
$f$ exposes $[x_1,x_2]$). Then the functional
$\tilde{f}=f-\frac{s-t}{b_j}(H-m_j)$ equals $t$ at $x_1,x_2,w_0$, is
strictly below $t$ on $A_j\setminus\{w_0\}$ and on
$\{H=m_j+b_j\}\setminus[x_1,x_2]$, and at any vertex of $P_j$ with
$H-m_j>b_j$ satisfies $\tilde{f}<s-\frac{s-t}{b_j}\cdot b_j=t$. Thus
$\tilde{f}$ exposes the triangle $\conv\{x_1,x_2,w_0\}$ in $P_j$, a
contradiction. By connectivity of the $1$-skeleton of $A_{j+1}$,
$\lin(A_{j+1}-A_{j+1})\subseteq\lin(A_j-A_j)\subseteq\lin(A-A)$.

Iterating until $H$ is constant on $P_\ell=L$ gives $\dim L=n-\ell$. If
$H$ is integer-valued on $\vertset(P)$, each step increases $m_j$ by at
least $1$, so $h\ge\ell$ and $\dim L=n-\ell\ge n-h\ge n-w$. For general
real $H$ with at most $m+1$ distinct vertex values, we have $\ell\le m$
and $\dim L\ge n-m$.

(c) First note that for any face $G$ of $P$, a relative illuminating
cover of $G$ in $\aff(G)$ (taking the single direction $0$ when
$\dim G=0$, so $I(\text{point})=1$) lifts to a cover of $G$ in $P$ of
the same size by a small common tilt: fix $z\in G$ and $p_0\in\intr(P)$,
and replace each direction $v\in\lin(G-G)$ by $v+\varepsilon(p_0-z)$
with $\varepsilon>0$ small; if $y+\tau v\in\relint(G)$ ($\tau>0$), then
\[
  y+\tau\bigl(v+\varepsilon(p_0-z)\bigr)
  = \tau\varepsilon\,p_0 + (1-\tau\varepsilon)\Bigl(z + \frac{y+\tau v-z}{1-\tau\varepsilon}\Bigr)\in\intr(P)
\]
for sufficiently small $\varepsilon>0$ (and when $\dim G=0$, the single
direction $p_0-z$ illuminates $z$).

Now assume $b<H_{\max}$, and let $v\in\lin(B-B)$ illuminate $u\in B$ in
$\aff(B)$, where $[x,u]$ is the unique descending edge of $x$
($H(x)=b$). Because $0<b<H_{\max}$, the hyperplane $\{H=b\}$ strictly
separates $B$ from $C$, hence meets $\intr(P)$ and cannot support $P$.
Therefore every nonzero outward normal $g$ of $P$ at $x$ has nonzero
restriction to $\lin(B-B)$, and by $B-u\subseteq T_x$ that restriction is
maximized on $B$ at $u$, hence $g(v)<0$. Thus $v$ illuminates $x$ in
$P$. By openness, the small common tilt above preserves strict
illumination of the finitely many height-$b$ vertices while illuminating
$B$ in $P$.

Finally, if $H$ takes only two values on $\vertset(P)$, then
$\vertset(P)\subseteq B\cup C$, so separate tilted relative covers of
$B$ and $C$ give $I(P)\le I(B)+I(C)$. If $H$ takes three values
($0<b<H_{\max}$), a tilted relative cover of $B$ illuminates $B$ and the
$b$-layer while a tilted relative cover of $C$ illuminates $C$. If $H$
takes four values ($0<b<b'<H_{\max}$) and $C$ is a facet, applying the
same first-layer transfer to $H_{\max}-H$ from $C$ (whose first positive
value $H_{\max}-b'$ is strictly less than $H_{\max}$) illuminates $C$
and the $b'$-layer, again yielding $I(P)\le I(B)+I(C)$.
\end{proof}

\begin{lemma}[Local four-height illumination]\label{lem:local-four}
Let $P$ be an $n$-polytope ($n\ge 1$) with no triangular $2$-face. Let
$\mathcal{F}$ be either (i)~the class of all nonparallelogram $2$-faces,
or (ii)~the class of all $2$-faces with at least five vertices, in which
case assume additionally that every $2$-face of $P$ is either a
parallelogram or belongs to $\mathcal{F}$. Suppose that for every facet
$B$ of $P$ containing a member of $\mathcal{F}$, the normalized affine
slack $t_B\in[0,1]$ of $B$ takes either at most three values on
$\vertset(P)$, or four values $0<a<b<1$ with $b\ge 1/2$. Then
$I(P)\le 2^n$, with equality precisely when $P$ is a parallelotope.
\end{lemma}

\begin{proof}
We first note that every nonparallelotope zonotope $P=\sum_{i=1}^k[0,e_i]$
($k>n$) satisfies $I(P)\le 2^n-1$. Indeed, choose a basis $e_1,\dots,e_n$
among the generators, so $P=B_0+Z'$ with $B_0=\sum_{i=1}^n[0,e_i]$. At
any boundary point $x=b+z'$ ($b\in B_0$, $z'\in Z'$), every outward
normal $w$ to $P$ at $x$ also supports $B_0$ at $b$, so in basis
coordinates all outward normals at $x$ lie in a single closed orthant
(depending on $x$). Normalize the coordinate bounding box of $P$ to
$[0,1]^n$. Since $P$ is not a parallelotope, some corner of $[0,1]^n$ is
missing from $P$; reflect coordinates so $(1,\dots,1)\notin P$. Set
$\delta=\min_{x\in P}\max_i(1-x_i)>0$ and choose $0<\varepsilon<\delta$.
Use $2^n-1$ directions: omit the all-negative open orthant; for each
$i\in\{1,\dots,n\}$ take the vector with component $+\varepsilon$ in
coordinate $i$ and $-1$ elsewhere; and take one arbitrary vector in each
remaining non-all-negative open orthant. Any boundary point $x$ whose
outward normals do not all lie in the nonnegative orthant is illuminated
by the retained opposite open orthant. If all outward normals at $x$ are
nonnegative, pick $i$ with $1-x_i\ge\delta$. If the $i$-th vector fails
at $x$, some nonzero outward normal $w\ge 0$ at $x$ satisfies
$\varepsilon w_i\ge\sum_{j\ne i}w_j$, forcing $w_i>0$. Choosing $y\in P$
with $y_i=1$ (possible by the bounding-box normalization) gives
$\delta w_i\le (1-x_i)w_i=(y_i-x_i)w_i\le\sum_{j\ne i}w_j(x_j-y_j)\le
\sum_{j\ne i}w_j\le\varepsilon w_i$, a contradiction.

We now prove the lemma by induction on $n$. The hypothesis is inherited
by every face $G$ of $P$, because every facet of $G$ is cut out by a
facet of $P$ and restricting $t_B$ to $G$ either reduces the number of
vertex values to at most three or keeps all four values with the same
normalization. The base cases $n=1$ and $n=2$ hold trivially and by
Lemma~\ref{lem:planar-poly}(a), respectively.

Let $n\ge 3$. If $P$ has no $2$-face in $\mathcal{F}$, then by hypothesis
every $2$-face of $P$ is a parallelogram, so $P$ is a zonotope by
Lemma~\ref{lem:zonotope}(a), and the argument above gives $I(P)<2^n$
unless $P$ is a parallelotope. Otherwise choose a facet $B$ containing a
member of $\mathcal{F}$. Then $B$ is not a parallelotope, so induction
gives $I(B)\le 2^{n-1}-1$. Let $C=\{x\in P:t_B(x)=1\}$ be the opposite
face, of dimension $k\le n-1$, with $I(C)\le 2^k$ by induction (taking
$I(C)=1$ for $k=0$). If $t_B$ takes at most three values on $\vertset(P)$,
or four values and $k=n-1$ (so $C$ is a facet), then
Lemma~\ref{lem:height-descent}(c) gives $I(P)\le I(B)+I(C)<2^n$.

It remains to handle four values $0<a<b<1$ ($b\ge 1/2$) with $k<n-1$.
Applying Lemma~\ref{lem:height-descent}(b) to $1-t_B$ (which has minimum
face $C$ and takes four distinct vertex values) yields a face $L$ with
$\dim L\ge n-3$ and $\lin(L-L)\subseteq\lin(C-C)$, so $k\ge n-3$ and
$q:=n-1-k\in\{1,2\}$. Project $P$ modulo $E=\lin(C-C)$ to a
$(q+1)$-polytope $\bar{P}$ in coordinates $(x,s)$ where $s=(1-t_B)/(1-b)$
is the rescaled depth, placing $C$ at the apex $o=(0,0)$, the $b$-layer
at depth $s=1$, and $B$ at depth $D=1/(1-b)\ge 2$. Write
$\bar{P}\cap\{s=1\}=S\times\{1\}$ and $\bar{P}\cap\{s=D\}=\bar{B}\times\{D\}$,
identifying the $q$-dimensional horizontal section $S$ and the projection
$\bar{B}$ of $B$ with subsets of $\R^q$. By convexity from the apex $o$,
we have $\bar{B}\subseteq DS$.

We claim that $o$ and all points of $S\times\{1\}$ can be illuminated in
$\bar{P}$ by at most $2^q$ directions $\bar{d}_1,\dots,\bar{d}_r$
($r\le 2^q$). Indeed, any horizontal direction illuminating a point of
$S$ in $\R^q$ illuminates it in $\bar{P}$ because
$\relint(S\times\{1\})\subset\intr(\bar{P})$. If $q=2$ and $S$ is not a
parallelogram, Lemma~\ref{lem:planar-poly}(a) provides $3$ horizontal
directions for $S\times\{1\}$, and one direction $(v_0,1)$ with
$v_0\in\relint(S)$ illuminates $o$, for $4=2^2$ directions. Otherwise
$S$ is a $q$-parallelotope ($q\in\{1,2\}$); choose a horizontal linear
basis and shear $\bar{P}$ horizontally fixing $o$ so that $S=[0,1]^q$.
Since $D\ge 2$, the $2^q$ translates
$r+(D-1)[0,1]^q$ ($r\in\{0,1\}^q$) cover $[0,D]^q\supseteq\bar{B}$, so
$\relint(\bar{B})$ meets $r+(D-1)(0,1)^q$ for some corner $r\in\{0,1\}^q$.
Choose $v\in(0,1)^q$ with $r+(D-1)v\in\relint(\bar{B})$. Then
$(v,1)$ illuminates $o$ (reaching $(v,1)\in\intr(\bar{P})$) and also
illuminates $(r,1)$ (since $(r,1)+\lambda(v,1)$ lies on the open segment
from $(r,1)$ to $(r+(D-1)v,D)\in\relint(\bar{B}\times\{D\})$, hence in
$\intr(\bar{P})$ for $0<\lambda<D-1$). Reflect $S$ so $r=(1,\dots,1)$, and take $2^q-1$
horizontal directions, one in each open orthant of $\R^q$ other than the
all-negative orthant: every $x\in[0,1]^q\setminus\{r\}$ either has some
$x_i=0$ (illuminated by the orthant with $+1$ on $\{j:x_j=0\}$ and $-1$
elsewhere) or has $x_i<1$ and all $x_j>0$ (illuminated by the orthant
with $+1$ only in coordinate $i$). Together with $(v,1)$, this gives
$2^q$ directions in $\bar{P}$.

Now pair each lift $w_j\in\R^n$ of $\bar{d}_j$ ($1\le j\le 2^q$) with
each direction $v_i\in E$ of a relative cover of $C$ ($1\le i\le I(C)$,
taking $v_1=0$ when $k=0$), forming the $2^q I(C)$ vectors
$v_i+\varepsilon w_j$. For any vertex $y$ of $P$ at height $b$,
Lemma~\ref{lem:height-descent}(a) applied to $1-t_B$ supplies a unique
ascending edge $[y,u]$ with $u\in C$ and $C-u\subseteq T_y$. Pick $v_i$
serving $u$ in $C$ and $\bar{d}_j$ serving $\pi(y)$ in $\bar{P}$. Every
outward facet normal $g$ of $P$ at $y$ with $g|_E\ne 0$ satisfies
$g(v_i)<0$; every $g$ with $g|_E=0$ descends to a nonzero outward normal
to $\bar{P}$ at $\pi(y)$, giving $g(v_i+\varepsilon w_j)=\varepsilon g(w_j)<0$.
The same holds at every vertex $y\in C$ (using $u=y$ and $\bar{d}_j$
serving $o$). Hence for sufficiently small $\varepsilon>0$, these
$2^q I(C)\le 2^{n-1}$ directions illuminate $C$ and the $b$-layer, while
a tilted cover of $B$ illuminates $B$ and the $a$-layer by
Lemma~\ref{lem:height-descent}(c) (since $a<1$), yielding
$I(P)\le I(B)+2^q I(C)\le (2^{n-1}-1)+2^{n-1}=2^n-1$. Conversely, the
$2^n$ vertices of a parallelotope are pairwise antipodal and need $2^n$
directions.
\end{proof}

\section{Sharp lower lattice volumes and small-volume illumination}\label{sec:volumes}

Throughout this section, $P$ is a lattice $n$-polytope ($n\ge 1$) with
no triangular $2$-face. For each facet $B$ of $P$, let $h_B$ denote its
primitive integral affine slack (vanishing on $B$, nonnegative on $P$,
with linear part mapping the ambient lattice onto $\Z$), and let
$w_B=\max_{x\in P} h_B(x)$ be the primitive lattice width in direction
$B$. For any vertex $x\in\vertset(P)$, coning the facets of $P$ to $x$
gives the exact lattice-volume identity
\begin{equation}\label{eq:coning}
  n\,V(P) = \sum_{B} h_B(x)\,V(B),
\end{equation}
because $h_B$ is the last coordinate in a lattice basis whose first
$n-1$ vectors span the induced lattice of $B$.

When $P$ is centrally symmetric, every facet $B$ has an opposite facet
$C$ of equal relative volume $V(C)=V(B)$ at height $h_B=w_B$. For
$s\in[0,1]$, the horizontal slice of $P$ at height $s w_B$ contains the
Minkowski interpolate $(1-s)B+sC$. By the Brunn--Minkowski inequality in
the common horizontal space~\cite[Theorem~7.1.1]{Schneider2014} and
integration in $h_B$,
\begin{equation}\label{eq:cs-slice}
  V(P) \ge w_B\,V(B).
\end{equation}
Equality in~\eqref{eq:cs-slice} forces $P$ to be a prism over $B$ (up
to shear) and $B$ to be centrally symmetric: equality of integrals gives
equality in Brunn--Minkowski at an interior parameter $s\in(0,1)$, so
$B$ and $C$ (having equal positive relative volume) are translates
($n\ge 3$; for $n\le 2$ these are points or parallel segments of equal length), $\conv(B\cup C)$ fills $P$ by volume
equality, and central symmetry of $P$ makes $B$ centrally symmetric.

\subsection{Proof of Theorem~\ref{thm:volumes}(a) and~(c)}

\begin{proof}[Proof of Theorem~\ref{thm:volumes}(a)]
We induct on $n$, with $V(\text{point})=1$ ($n=0$) and $V(P)\ge 1$
immediate for $n=1$. Fix a vertex $v\in\vertset(P)$ and set
$H=\sum_{B\ni v} h_B$. The unique minimum of $H$ on $P$ is $0$ at
$A=\{v\}$ (the incident facets intersect in $v$ alone), so
$\lin(A-A)=\{0\}$. Applying Lemma~\ref{lem:height-descent}(b) to the
integral affine function $H$ yields a face $L$ with
$\lin(L-L)\subseteq\{0\}$ (hence $\dim L=0$, a vertex $x$) and
$0=\dim L\ge n-H(x)$, so $H(x)\ge n$. By~\eqref{eq:coning} and induction
on the facets, $n\,V(P)=\sum_B h_B(x)\,V(B)\ge H(x)\ge n$, giving
$V(P)\ge 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:volumes}(c)]
Let $R$ be a $2$-face of $P$ with at least five vertices. We induct on
$n\ge 2$. For $n=2$ ($P=R$ has $m\ge 5$ vertices), each edge slack $h_e$
vanishes at its two endpoints and equals $1$ at at most two other
vertices (by convexity), so $\sum_{x\in\vertset(P)} h_e(x)\ge 2(m-4)+2=2m-6\ge m-1$ for $m\ge 5$. Thus the average over
$x\in\vertset(P)$ of $\sum_e h_e(x)$ is at least $m-1\ge 4$, so by
\eqref{eq:coning} (with $V(e)\ge 1$), $2V(P)\ge 4$, i.e.\ $V(P)\ge 2$.
If $V(P)=2$, then every edge must have lattice length $V(e)=1$ (primitive).
Among the $m\ge 5$ vertices, two agree modulo $2\Lambda$ by pigeonhole;
they are nonadjacent by primitivity, so their midpoint is an interior
lattice point of $P$. Fanning from this interior lattice point to the
$m\ge 5$ edges partitions $P$ into $m\ge 5$ lattice triangles, each of
lattice area at least $1/2$, giving $V(P)\ge 5/2>2$, a contradiction.

For $n\ge 3$, every facet containing $R$ has volume $>2$ by induction,
and every other facet has volume $\ge 1$ by Theorem~\ref{thm:volumes}(a).
Set $H=\sum_{B\supseteq R} h_B$, whose minimum face is $R$. If $H(x)\ge n$
at some vertex $x$, then~\eqref{eq:coning} gives $n\,V(P)>2H(x)\ge 2n$.
Otherwise, Lemma~\ref{lem:height-descent}(b) yields a face $L$ of
dimension $j\in\{1,2\}$ (since $\lin(L-L)\subseteq\lin(R-R)$ gives
$j\le 2$, while $H<n$ gives $j\ge 1$) on which $H$ takes a constant value
$h\ge n-j\ge 1$. Pick five facets $B_1,\dots,B_5$ cutting out five
distinct edges of $R$, let $g_1,\dots,g_5$ be their primitive slacks,
and set $T=\sum_{i=1}^5 g_i$. None of $B_1,\dots,B_5$ contains $R$. We
show that $T(x)\ge 2j$ for some vertex $x\in\vertset(L)$:
\begin{itemize}
\item If $j=1$, at most two edges of $R$ are parallel to $L$, so at
  least three $g_i$ vary along $L$. Each contributes at least $1$ to the
  sum of $T$ over the two endpoints of $L$, so the sum is at least $3$,
  forcing $T(x)\ge 2$ at some endpoint $x$.
\item If $j=2$, $\lin(L-L)=\lin(R-R)$, so the five $g_i$ have nonzero
  horizontal linear parts in five distinct oriented directions on $L$.
  If $L$ has $m\ge 5$ vertices, each $g_i$ sums to at least $m-1$ over
  $\vertset(L)$ (since at most two vertices give $0$ and at most two give
  $1$, and $2m-6\ge m-1$), giving average $T\ge 5(m-1)/m\ge 4$, hence
  $T(x)\ge 4$ at some vertex $x$. If $L$ has $4$ vertices, each $g_i$
  sums to at least $2$ over $\vertset(L)$, and any $g_i$ not vanishing
  on an entire edge of $L$ sums to at least $4$ (with at most one zero,
  it cannot take three ones without three collinear vertices). Since
  there are five distinct oriented directions and only four edges of $L$,
  at least one $g_i$ sums to $\ge 4$, so $\sum_{x\in\vertset(L)} T(x)\ge 12$.
  If $T(x)\le 3$ at all four vertices, then $T\equiv 3$ on $\vertset(L)$,
  exactly four slacks vanish on the four edges of $L$ with values
  $\{0,0,1,1\}$ each (summing to $2$ at every vertex), forcing the fifth
  slack to be constant $1$ on $L$, impossible. Thus $T(x)\ge 4$ at some
  vertex $x\in\vertset(L)$.
\end{itemize}
At this vertex $x$, \eqref{eq:coning} gives
$n\,V(P)=\sum_B h_B(x)V(B)>2h+T(x)\ge 2(n-j)+2j=2n$, so $V(P)>2$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:volumes}(b) (bound \texorpdfstring{$3/2$}{3/2} and uniqueness)}

We first record a lemma for lattice polytopes with two transverse facets
along a primitive lattice direction, used both for the bound $3/2$ and
for its equality characterization.

\begin{lemma}[Two transverse facets]\label{lem:two-transverse}
Let $P$ be a lattice $n$-polytope ($n\ge 2$) without triangular $2$-faces,
and suppose there is a primitive lattice direction $e$ along which
exactly two facets $B^-,B^+$ of $P$ have nonconstant slack. Project along
$\R e$ to a lattice $(n-1)$-polytope $Q$. Then $P$ consists of vertical
intervals over $Q$ between affine functions $\ell,u:Q\to\R$ integral on
$\vertset(Q)$, $Q$ is affinely equivalent to $B^-$ and has no triangular
$2$-face, and the length $f=u-\ell$ satisfies $f(q)\ge 1$ for every
$q\in\vertset(Q)$. Consequently:
\begin{enumerate}
\item[(a)] if $P$ is not a parallelotope and every nonparallelotope
  lattice $(n-1)$-polytope without triangular $2$-faces has volume at
  least $3/2$, then $V(P)\ge 3/2$;
\item[(b)] if $n\ge 3$, $V(P)=3/2$, and every nonparallelotope lattice
  $(n-1)$-polytope without triangular $2$-faces has volume at least
  $3/2$ with equality only for lattice-affine copies of
  $T\times[0,1]^{n-3}$, then $P$ is lattice-affinely equivalent to
  $T\times[0,1]^{n-2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Complete $e$ to a lattice basis by placing $e$ last. Every facet
inequality other than $B^-,B^+$ is vertical (independent of the last
coordinate), while $B^-,B^+$ give lower and upper affine bounds
$\ell(q)\le z\le u(q)$ over $Q$, both integral at every vertex of $Q$
because their graphs over $\vertset(Q)$ are vertices of $P$. Thus $B^-$
projects bijectively onto $Q$, so $Q$ has no triangular $2$-face. If
$f(q)=0$ at some $q\in\vertset(Q)$, connectivity of the $1$-skeleton of
$Q$ and full-dimensionality of $P$ yield an edge $[q_1,q_2]$ of $Q$ with
$f(q_1)=0<f(q_2)$, whose preimage in $P$ is a triangular $2$-face,
impossible. Hence $f\ge 1$ on $Q$, and Fubini gives
$V(P)=\int_Q f\,dq\ge V(Q)$.

For~(a): if $Q$ is not a parallelotope, the dimension-$(n-1)$ hypothesis
gives $V(P)\ge V(Q)\ge 3/2$; if $Q$ is a parallelotope
and $f$ is constant then $P$ is a parallelotope by a shear, whereas if
$f$ is nonconstant on the parallelotope $Q$, its integral average over
$Q$ is the midpoint of its two distinct positive integral extrema
(hence $\ge 3/2$), giving $V(P)\ge (3/2)V(Q)\ge 3/2$.

For~(b): suppose $V(P)=3/2$. Then $V(Q)\le 3/2$. If $Q$ is not a
parallelotope, the dimension-$(n-1)$ bound forces $V(Q)=3/2$ and
$f\equiv 1$, so by hypothesis $Q$ is lattice-affinely equivalent to
$T\times[0,1]^{n-3}$. If $Q$ is a parallelotope, integrality forces
$V(Q)=1$, so in unit cube coordinates on $Q$ the average of the
nonconstant positive integral affine function $f$ is $3/2$; its extrema
are $1$ and $2$, so its linear coefficients are integers whose absolute
values sum to $1$, giving $f=1+x_1$ after coordinate permutation and
reflection. In both cases $\vertset(Q)$ affinely generates the quotient
lattice, so the vertex-integral affine function $\ell$ is integral on
the quotient lattice and can be subtracted by a lattice shear and
translation. This puts $P$ in the form $T\times[0,1]^{n-2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:volumes}(b)]
A lattice parallelotope has integral volume, so its volume is not $3/2$, and
we may assume throughout that $P$ is not a parallelotope.
We prove both the bound $V(P)\ge 3/2$ and the uniqueness of
$T\times[0,1]^{n-2}$ by simultaneous induction on $n\ge 2$ (for $n=1$
every polytope is a parallelotope). First, if $P$ has no nonparallelogram
quadrilateral $2$-face, then either $P$ has a $2$-face with $\ge 5$
vertices (giving $V(P)>2$ by Theorem~\ref{thm:volumes}(c)) or every
$2$-face is a parallelogram (giving $V(P)\ge 3$ by
Lemma~\ref{lem:zonotope}(a),(c)). Thus we may assume $P$ has a
nonparallelogram quadrilateral $2$-face $R$.

For $n=2$ ($P=R$), triangulating along a diagonal writes $V(P)$ as a sum
of two lattice triangle areas (each a positive half-integer), so
$V(P)\ge 1$ and $V(P)\in\frac{1}{2}\Z$. If $V(P)=1$, both triangles are
unimodular; placing the diagonal at $(0,0)$ and $(1,0)$ in a lattice
basis puts the other vertices at $(a,1)$ and $(b,-1)$ with $a,b\in\Z$.
Relative interior intersection of the diagonals forces $0<(a+b)/2<1$, so
$a+b=1$ and $P$ is a parallelogram, excluded. Hence $V(P)\ge 3/2$. If
$V(P)=3/2$, the two diagonal triangles have lattice areas $1/2$ and $1$.
In a lattice affine frame putting the diagonal at $(0,0),(1,0)$ and the
smaller triangle's vertex at $(0,1)$, the fourth vertex is $(b,-2)$ with
$b\in\Z$; interior intersection of the diagonals forces $0<b/3<1$, hence
$b\in\{1,2\}$. The unimodular reflection $(x,y)\mapsto(1-x-y,y)$ fixes
$(0,1)$, swaps $(0,0)$ and $(1,0)$, and exchanges $b=1$ with $b=2$. For
$b=1$, the unimodular affine map $(x,y)\mapsto(y+2x,1-x)$ sends
$(0,0),(1,0),(0,1),(1,-2)$ to $(0,1),(2,0),(1,1),(0,0)$, which is $T$.

Now let $n\ge 3$. Set $H=\sum_{B\supseteq R} h_B$ and
$T_{\mathrm{out}}=\sum_{B\nsupseteq R} h_B$. By induction on facets
containing $R$ and Theorem~\ref{thm:volumes}(a) on all other facets,
\eqref{eq:coning} gives for every vertex $x\in\vertset(P)$,
\begin{equation}\label{eq:three-halves-cone}
  n\,V(P) = \sum_B h_B(x)\,V(B) \ge \frac{3}{2}H(x) + \sum_{B\nsupseteq R} V(B)\,h_B(x)
  \ge \frac{3}{2}H(x) + T_{\mathrm{out}}(x).
\end{equation}
Apply Lemma~\ref{lem:height-descent}(b) to $H$ (whose minimum face is
$R$) to obtain a face $L$ of dimension $j\in\{0,1,2\}$ with
$\lin(L-L)\subseteq\lin(R-R)$ on which $H$ takes a constant value
$h\ge n-j$.

\emph{Proof of $V(P)\ge 3/2$.}
If $j=0$, then $h\ge n$ and~\eqref{eq:three-halves-cone} gives
$n\,V(P)\ge 3n/2$.
If $j=2$, pick four facets cutting out the four sides of $R$; their
slacks vary on $L$ in four distinct oriented directions. If $L$ has
$m\ge 5$ vertices, each of these four slacks sums to at least $m-1$, so
the average of $T_{\mathrm{out}}$ on $\vertset(L)$ is at least
$4(m-1)/m>3$ (for $m\ge 5$, $4(m-1)/m\ge 16/5>3$), so some vertex
has $T_{\mathrm{out}}\ge 4\ge 3$. If $L$ is a quadrilateral, each of
the four slacks sums to at least $2$; if $T_{\mathrm{out}}\le 2$ at all
four vertices, then each of the four slacks sums to $2$ and takes values
$\{0,0,1,1\}$ on $L$, so each vanishes on one edge of $L$ and is
constant $1$ on the opposite edge, forcing the four oriented normals of
$R$ to occur in opposite pairs and making $R$ a parallelogram, excluded.
Thus $T_{\mathrm{out}}(x)\ge 3$ at some $x\in\vertset(L)$, and
\eqref{eq:three-halves-cone} gives $n\,V(P)\ge \frac{3}{2}(n-2)+3=3n/2$.
If $j=1$ ($L$ an edge): if $T_{\mathrm{out}}\ge 2$ at either endpoint of
$L$, then~\eqref{eq:three-halves-cone} gives
$n\,V(P)\ge\frac{3}{2}(n-1)+2>3n/2$. Otherwise $T_{\mathrm{out}}$ sums to
at most $2$ over the two endpoints of $L$. Among four facets cutting out
the sides of $R$, at least two have slacks varying along $L$ (at most
two sides of $R$ are parallel to $L$), while all facets containing $R$
are constant on $L$. Each varying slack contributes at least $1$ to the
endpoint sum, so \emph{exactly} two facets have nonconstant slack along
$L$, taking values $0,1$ and $1,0$ on its endpoints. Their slack change
$1$ makes the edge vector $e$ of $L$ primitive, and
Lemma~\ref{lem:two-transverse}(a) gives $V(P)\ge 3/2$.

\emph{Uniqueness at $V(P)=3/2$.}
Suppose now $V(P)=3/2$. We inspect the three cases $j\in\{0,1,2\}$ for
$L$ in~\eqref{eq:three-halves-cone}:
\begin{itemize}
\item \emph{Case $j=0$ ($L=\{x\}$):} Here $h=n$, and equality in
  \eqref{eq:three-halves-cone} forces every facet of $P$ missing $x$ to
  contain $R$ and have volume $3/2$. Pick one such facet $B$. By
  induction, $B$ is lattice-affinely equivalent to $T\times[0,1]^{n-3}$,
  in which $R$ is the trapezoid over some corner of $[0,1]^{n-3}$. Let
  $R'$ be the copy of $T$ over the opposite corner of $[0,1]^{n-3}$
  (taking $R'=R$ if $n=3$). No facet of $P$ missing $x$ other than $B$
  can contain $R'$ (any face of $B$ containing both $R$ and $R'$ equals
  $B$). Let $C$ be the intersection of all facets of $P$ containing $R'$
  other than $B$ (taking $C=P$ if empty). Then $C$ is a face containing
  $x$ with $C\cap B=R'$. At a point of $\relint(R')$ the inequalities of all
  facets that do not contain $R'$ are strict, so the hyperplanes of the facets
  containing $R'$ intersect exactly in $\aff(R')$. Since $x\notin B$, $\dim C\ge 3$, while
  dropping the single equation of $B$ from the facet equations defining
  $R'$ increases the affine solution dimension by at most $1$, so
  $\dim C=3$. Every facet of $C$ missing $x$ is cut out by a facet of
  $P$ missing $x$, which contains $R$ and hence has linear part vanishing
  on $\lin(R-R)=\lin(R'-R')$; thus every facet of $C$ missing $x$ is
  parallel to the plane of $R'$. In particular, the slice of $C$ through $x$ parallel to $R'$ is
  $\{x\}$ alone (a second point would give a ray from $x$ keeping all
  slacks through $x$ nonnegative and all other facet slacks constant,
  contradicting boundedness of $C$). By convexity and extremality of
  $x$, this plane supports $C$ at $x$ alone, so $R'$ is the unique facet
  of $C$ missing $x$. Every vertex of $C$ other than $x$ lies in $R'$,
  making $C$ a $3$-dimensional pyramid over $R'$ with triangular lateral
  faces, impossible.
\item \emph{Case $j=1$ ($L$ an edge):} Equation~\eqref{eq:three-halves-cone}
  leaves at most $3/2$ at each endpoint of $L$ for
  $\sum_{B\nsupseteq R} V(B)h_B(x)$, so $T_{\mathrm{out}}\le 1$ at each
  endpoint. Exactly two facets vary along $L$ (with values $0,1$ and
  $1,0$), and Lemma~\ref{lem:two-transverse}(b) yields
  $P\cong T\times[0,1]^{n-2}$.
\item \emph{Case $j=2$ ($L$ a $2$-face):} Equation~\eqref{eq:three-halves-cone}
  leaves at most $3$ per vertex of $L$ for
  $\sum_{B\nsupseteq R} V(B)h_B(x)$. As shown above, $L$ cannot have
  $m\ge 5$ vertices (giving $4(m-1)>3m$), so $L$ is a quadrilateral,
  some vertex of $L$ has $T_{\mathrm{out}}\ge 3$ from the four facets
  cutting out the edges of $R$, and equality there forces $h=n-2>0$ and
  some facet through $R$ of volume $3/2$. By induction, $R$ is a lattice
  copy of $T$, which has a length-$2$ edge. The chosen facet $B^*$
  cutting out this length-$2$ edge has volume $V(B^*)\ge 3/2$ (a
  parallelotope containing a length-$2$ lattice edge has integral volume
  $\ge 2$, and any nonparallelotope has volume $\ge 3/2$). On the
  quadrilateral $L$, the four chosen slacks each sum to at least $2$,
  and their combined unweighted sum over the four vertices of $L$ is at
  least $10$: if $L$ is a parallelogram then each slack sum is even by
  the diagonal identity and not all four can be $2$ (that would force
  opposite pairs of normals on $R$); if $L$ is not a parallelogram then
  at most two distinct oriented directions can achieve slack sum $2$
  (such a slack exposes an edge parallel to the opposite edge, and $L$
  has at most one parallel pair of edges). Weighting $B^*$ by
  $V(B^*)\ge 3/2$ raises the weighted sum over $\vertset(L)$ from at
  least $10$ to at least $11$ (adding $\ge\frac{1}{2}\cdot 2=1$). Any
  fifth facet with nonconstant slack on $L$ would contribute at least
  $2$ more, exceeding the total budget $4\cdot 3=12$. Hence only the
  four chosen facets vary along $\lin(R-R)$. Along the primitive
  direction $e$ of the length-$2$ edge of $R$, only two of these four
  facets vary (since $R$ is a trapezoid, its two parallel edges have
  constant slack along $e$), and all other facets of $P$ are constant
  along $\lin(R-R)\ni e$. Lemma~\ref{lem:two-transverse}(b) completes
  the proof.
\end{itemize}
\end{proof}

\subsection{Proof of Theorem~\ref{thm:volumes}(d) and Theorem~\ref{thm:small-vol-illum}}

\begin{proof}[Proof of Theorem~\ref{thm:volumes}(d)]
First observe that any centrally symmetric lattice $n$-polytope $P$
without triangular $2$-faces that is not a parallelotope satisfies
$V(P)>2$. Indeed, if every $w_B=1$, then every $2$-face has vertices on
two parallel lines for each edge and no triangles, hence every $2$-face
is a parallelogram, so $P$ is a parallelotope by
Lemma~\ref{lem:zonotope}(a),(b). Thus some $w_B\ge 2$; if $V(P)\le 2$,
then~\eqref{eq:cs-slice} and Theorem~\ref{thm:volumes}(a) force $w_B=2$,
$V(B)=1$, and equality in~\eqref{eq:cs-slice}, making $P$ a prism over a
centrally symmetric lattice $(n-1)$-polytope $B$ of volume $1$, which by
induction is a parallelotope, so $P$ is a parallelotope.

Now suppose $P$ is centrally symmetric, not a parallelotope, and
$V(P)\le 3$. If every $2$-face of $P$ is centrally symmetric,
Lemma~\ref{lem:zonotope}(a),(c) gives $V(P)\ge 3$ with equality uniquely
for $H\times[0,1]^{n-2}$. Assume for the remainder that $P$ has a
nonparallelogram $2$-face $R$ (we will prove $V(P)\ge 3$ and that
equality forces $R$ to be centrally symmetric, returning to
Lemma~\ref{lem:zonotope}(c)).

Every facet $B\supseteq R$ is not a parallelotope, so $V(B)\ge 3/2$ by
Theorem~\ref{thm:volumes}(b). By~\eqref{eq:cs-slice}, if $w_B\ge 2$ then
$w_B=2$, $V(B)=3/2$, and equality in~\eqref{eq:cs-slice} makes $B$ a
centrally symmetric nonparallelotope of volume $3/2$, contradicting the
bound $V(B)>2$ just proved. Hence $w_B=1$ for every facet $B\supseteq R$.

Project $P$ along the $2$-plane $\lin(R-R)$ to a lattice $(n-2)$-polytope
$Q$ (taking $Q$ a point of volume $1$ if $n=2$). Choosing $n-2$
independent facet slacks among $\{h_B:B\supseteq R\}$ gives coordinates
on the quotient in which every projected vertex of $P$ is binary
($\in\{0,1\}^{n-2}$) and hence is a vertex of $Q$. The image of $R$ has
exact fiber $R$, and every vertex fiber of $P\to Q$ is a face of $P$.

We check that $Q$ has no triangular $2$-face: if $Q$ had a triangular
$2$-face $\Delta$, restrict $P$ to the preimage face over $\Delta$,
choose a linear functional in $\lin(R-R)^*$ uniquely maximizing on each
of the three vertex fibers over $\Delta$, and add the lift of an affine
function on $\Delta$ equalizing those three maxima; since $\Delta$
contains no other projected vertices, this exposes a triangular $2$-face
of $P$, impossible. Hence $V(Q)\ge 1$ by Theorem~\ref{thm:volumes}(a).

Next, every vertex fiber over $\vertset(Q)$ is a polygon with the exact
same set of oriented edge normals in $\lin(R-R)$ as $R$. Indeed, over
any edge $[q_1,q_2]$ of $Q$, the preimage face is the convex hull of the
two endpoint fibers $F_{q_1},F_{q_2}$. If a linear functional on
$\lin(R-R)$ exposed an edge on one fiber and a single vertex on the
other, extending it and tilting along $[q_1,q_2]$ to tie the two maxima
would expose a triangular $2$-face in $P$. Starting from the polygon
$R$, an adjacent vertex fiber cannot be a point or segment (two
nonparallel edge normals of $R$ must both expose positive-dimensional
faces), and comparing both directions gives identical oriented edge
normal sets; connectivity of the $1$-skeleton of $Q$ propagates this to
all vertices of $Q$.

Let $o$ be the center of symmetry of $P$. By central symmetry of $P$,
the opposite face $2o-R$ is also a vertex fiber of $P\to Q$. Hence the
oriented edge normals of $R$ occur in opposite pairs. Since $R$ is not a
parallelogram, $R$ has $m\ge 6$ sides. On any lattice polygon with
$m\ge 6$ vertices, each edge slack has at most two $0$'s and two $1$'s on
the vertices, so sums to at least $2m-6$; averaging~\eqref{eq:coning}
over the $m$ vertices gives $2V\ge 2m-6\ge 6$, so every vertex fiber has
lattice area at least $3$.

By the planar Brunn--Minkowski inequality applied to convex combinations
of vertex fibers, every fiber of $P\to Q$ has lattice area at least $3$.
Fubini in a lattice basis adapted to $\lin(R-R)$ yields
$V(P)\ge 3V(Q)\ge 3$. Equality $V(P)=3$ forces every fiber to have area
$3$ (any fiber of area $>3$ would propagate to a positive-measure set in
$Q$ by interpolation), so interpolation between $R$ and $2o-R$ achieves
equality in planar Brunn--Minkowski, forcing $R$ and $2o-R$ to be
translates, i.e.\ $R$ is centrally symmetric. Since $R$ was an arbitrary
nonparallelogram $2$-face, every $2$-face of $P$ is centrally symmetric,
and Lemma~\ref{lem:zonotope}(c) forces $P=H\times[0,1]^{n-2}$ up to
lattice coordinates and translation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:small-vol-illum}]
(a) Suppose $V(P)\le 6$. For every facet $B$ containing a
nonparallelogram $2$-face, $V(B)\ge 3/2$ by Theorem~\ref{thm:volumes}(b).
If $w_B\ge 4$, then~\eqref{eq:cs-slice} forces $w_B=4$, $V(B)=3/2$, and
equality, making $B$ a centrally symmetric nonparallelotope of volume
$3/2$, contradicting Theorem~\ref{thm:volumes}(d). Hence $w_B\le 3$, so
$h_B$ takes values in $\{0,1,2,3\}$: either at most three vertex values,
or four values $\{0,1,2,3\}$ with normalized penultimate value $b=2/3\ge 1/2$.
Lemma~\ref{lem:local-four}(i) yields $I(P)\le 2^n$, with equality
precisely for parallelotopes.

(b) Suppose $V(P)\le 8$ and every $2$-face is a parallelogram or has at
least five vertices. For every facet $B$ containing a $2$-face with
$\ge 5$ vertices, Theorem~\ref{thm:volumes}(c) gives $V(B)>2$, so
\eqref{eq:cs-slice} forces $w_B\le 3$ (hence at most three vertex
heights, or $\{0,1,2,3\}$ with $b=2/3\ge 1/2$).
Lemma~\ref{lem:local-four}(ii) yields $I(P)\le 2^n$ with equality
precisely for parallelotopes. In particular, if $P+\vertset(P)=2P$, then
every face $G$ inherits $G+\vertset(G)=2G$ by exposure: a triangle fails
it at twice its barycenter, and every quadrilateral $2$-face is a
parallelogram by Lemma~\ref{lem:planar-poly}(b).

(c) Suppose $V(P)\le 12$ and every facet of $P$ is centrally symmetric.
We induct on $n$, with $n=1$ immediate and $n=2$ given by
Lemma~\ref{lem:planar-poly}(a). For $n\ge 3$, if every $2$-face is a
parallelogram then $P$ is a zonotope (Lemma~\ref{lem:zonotope}(a)),
settled by Lemma~\ref{lem:local-four}. Otherwise pick a facet $B$
containing a nonparallelogram $2$-face. Since $B$ is centrally symmetric
and not a parallelotope, Theorem~\ref{thm:volumes}(d) gives $V(B)\ge 3$,
so~\eqref{eq:cs-slice} yields $w_B\le 4$. Let $C$ be the opposite facet
(a translate of $B$ by central symmetry of $P$ and $B$).
\begin{itemize}
\item If $w_B=1$, all vertices lie on $B\cup C$, so $P$ is a prism over
  $B$ with $V(B)=V(P)\le 12$; if $w_B=4$, equality in~\eqref{eq:cs-slice}
  likewise makes $P$ a prism over $B$ with $V(B)=3\le 12$. In both cases,
  every facet of $B$ is centrally symmetric (its product with the prism
  segment is a facet of $P$, and projection preserves central symmetry),
  so induction gives $I(B)\le 2^{n-1}-1$, and tilting two covers of $B$
  and $C$ gives $I(P)\le 2I(B)<2^n$.
\item If $w_B\in\{2,3\}$, then~\eqref{eq:cs-slice} gives $V(B)\le 6$, so
  part~(a) yields $I(B)=I(C)\le 2^{n-1}-1$. Since $h_B$ takes at most
  four values on $\vertset(P)$ and $C$ is a facet,
  Lemma~\ref{lem:height-descent}(c) gives $I(P)\le I(B)+I(C)<2^n$.
\end{itemize}
Conversely, parallelotopes attain $I(P)=2^n$.
\end{proof}

\section{Exact coset-superlevel decomposition and strictness}\label{sec:coset}

\begin{proof}[Proof of Theorem~\ref{thm:coset-strict}]
(a) Extend a $\Z$-basis $e_1,\dots,e_r$ of $\Lambda$ to an $\R$-basis
$e_1,\dots,e_d$ of $\R^d$. In these coordinates
$\Lambda=\Z^r\times\{0\}^{d-r}$, and $D=[0,1)^r\times\R^{d-r}$ is a
Borel fundamental domain for $\R^d/\Lambda$. Since $U$ is bounded and
$\Lambda$ is discrete, the set
$S=\{\gamma\in\Lambda:(D+\gamma)\cap U\ne\emptyset\}$ is finite.

Fix any Borel probability measure $\mu$ on $U$ (extended by $0$ outside
$U$). For each $\gamma\in S$, define the finite Borel measure $\nu_\gamma$
on $D$ by $\nu_\gamma(A)=\mu((A+\gamma)\cap U)$ (and set $\nu_\gamma=0$
for $\gamma\in\Lambda\setminus S$), and set
$\sigma=\sum_{\gamma\in S}\nu_\gamma$, a Borel probability measure on
$D$. Choose Borel Radon--Nikodym densities
$w_\gamma=d\nu_\gamma/d\sigma:D\to[0,1]$ normalized so that
$w_\gamma(x)=0$ whenever $x+\gamma\notin U$ and
$\sum_{\gamma\in S} w_\gamma(x)=1$ for $\sigma$-a.e.\ $x\in D$; put
$w_\gamma\equiv 0$ for $\gamma\in\Lambda\setminus S$.

Pick any base label $y_0\in Y$ and set $Y_0=Y-y_0\subset\Lambda$ and
$Q_0=Q-y_0\subset\Lambda$. By translation invariance,
$V_\mu(Y)=V_\mu(Y_0)$ and $V_\mu(Q)=V_\mu(Q_0)$. For each $y'\in Y_0$
and $\beta\in\Lambda$, restricting $(\tau_{y'})_*\mu$ to $D+\beta$ and
pulling back by $-\beta$ yields $\nu_{\beta-y'}$, with $\sigma$-density
$w_{\beta-y'}$. Because $\{D+\beta:\beta\in\Lambda\}$ partitions $\R^d$
and only finitely many cells meet $U+Y_0$,
\[
  V_\mu(Y) = \int_D \sum_{\beta\in\Lambda} \max_{y'\in Y_0} w_{\beta-y'}(x)\,d\sigma(x),
  \qquad
  V_\mu(Q) = \int_D \sum_{\beta\in\Lambda} \max_{q'\in Q_0} w_{\beta-q'}(x)\,d\sigma(x)
\]
(with $\max_\emptyset=0$). For $x\in D$ and $\lambda\in(0,1)$, define
\[
  F_\lambda(x) = \{x+\gamma : \gamma\in S,\; w_\gamma(x)>\lambda\} \subset (x+\Lambda)\cap U.
\]
Then $\max_{y'\in Y_0} w_{\beta-y'}(x)>\lambda\iff x+\beta\in F_\lambda(x)+Y_0$.
Since $|F_\lambda(x)+Y_0|=|F_\lambda(x)+Y|$,
$|F_\lambda(x)+Q_0|=|F_\lambda(x)+Q|$, and
$\int_0^1 |F_\lambda(x)|\,d\lambda=\sum_{\gamma\in S} w_\gamma(x)=1$ for
$\sigma$-a.e.\ $x\in D$, Fubini--Tonelli gives both identities of~(a).

(b) Suppose $K$ is an $N$-rational polytope on $Y$ and
$\Lambda=\langle Y-Y\rangle$. Since $K$ is bounded of dimension $d$,
there exist $d$ normalized facet slacks $g_1,\dots,g_d$ whose linear
parts form a basis of $(\R^d)^*$. The invertible linear map
$L(v)=((g_1)_{\mathrm{lin}}(v),\dots,(g_d)_{\mathrm{lin}}(v))$ sends
$\Lambda$ into $(\frac{1}{N}\Z)^d$, so $\Lambda$ is discrete. Moreover,
$G(x)=(g_1(x),\dots,g_d(x))$ is injective and maps $(t+\Lambda)\cap U$
into $(G(t)+(\frac{1}{N}\Z)^d)\cap(0,1)^d$, which has at most $N$ values
per coordinate; hence $|(t+\Lambda)\cap U|\le N^d$ for all $t\in\R^d$.
Thus only finitely many rational values of
$(|F+Y|-|F+Q|)/|F|$ occur over nonempty $F\subset(t+\Lambda)\cap U$, so
the minimum $c=p/q$ ($1\le q\le N^d$) exists. Every nonempty
$F_\lambda(x)$ in~(a) satisfies $|F_\lambda(x)+Y|-|F_\lambda(x)+Q|\ge
c|F_\lambda(x)|$, so $V_\mu(Y)-V_\mu(Q)\ge c$. Conversely, the uniform
atomic probability measure $\mu_{F^*}$ on a minimizing subset $F^*$
satisfies $V_{\mu_{F^*}}(Y)-V_{\mu_{F^*}}(Q)=(|F^*+Y|-|F^*+Q|)/|F^*|=c$.

(c) \emph{(ii) $\Rightarrow$ quantitative bound $\Rightarrow$ (i).}
Fix $x\in D$ and $\lambda\in(0,1)$. If $F_\lambda(x)\cap O=\emptyset$,
the integrand in~(a) is $\ge 0=|F_\lambda(x)\cap O|/(qN^d)$. If
$t\in F_\lambda(x)\cap O$, then $F_\lambda(x)\subset(t+\Lambda)\cap U$
contains $t$, so $|F_\lambda(x)+Y|-|F_\lambda(x)+Q|>c|F_\lambda(x)|$.
Since the left-hand side is an integer and $c=p/q$, the difference is at
least $1/q\ge |F_\lambda(x)\cap O|/(qN^d)$ because
$|F_\lambda(x)\cap O|\le |F_\lambda(x)|\le N^d$. Integrating over
$(x,\lambda)$ gives $V_\mu(Y)-V_\mu(Q)\ge c+\mu(O)/(qN^d)$. When
$\supp(\mu)=K$, $\mu(O)>0$, yielding~(i).

\emph{(i) $\Rightarrow$ (ii).}
Suppose~(ii) fails, and let $\{O_k\}_{k=1}^\infty$ be a countable basis
of nonempty open subsets of $U$. Inductively construct $t_k\in O_k$ and
$F_k\subset(t_k+\Lambda)\cap U$ containing $t_k$ with
$|F_k+Y|-|F_k+Q|=c|F_k|$ and pairwise distinct cosets $t_k+\Lambda$:
given $t_1,\dots,t_{k-1}$, the finite set
$E_k=\bigcup_{j=1}^{k-1}((t_j+\Lambda)\cap U)$ has at most $(k-1)N^d$
points, so $O_k\setminus E_k$ is nonempty open in $U$, and failure of~(ii)
there produces $t_k\in O_k\setminus E_k$ and $F_k$ as required. Put
$\mu=\sum_{k=1}^\infty 2^{-k}\mu_{F_k}$. Every nonempty open
$W\subset U$ contains some $O_k$, so $\mu(W)\ge 2^{-k}/|F_k|>0$ and
$\supp(\mu)=K$. For $j\ne k$, $(F_j+Y)\cap(F_k+Y)=\emptyset$ (otherwise
$t_j-t_k\in\Lambda$), so
$\bigvee_{y\in Y}(\tau_y)_*\mu=\sum_{k=1}^\infty 2^{-k}\bigvee_{y\in Y}(\tau_y)_*\mu_{F_k}$
and similarly for $Q$, yielding $V_\mu(Y)-V_\mu(Q)=\sum 2^{-k}c=c$,
contradicting~(i).

\emph{(ii) $\Rightarrow$ (iii).}
The set $B=\{\gamma\in\Lambda:(U+\gamma)\cap\bd K\ne\emptyset\}$ is
finite, so $Z=\bigcup_{\gamma\in B}(\bd K-\gamma)$ is a finite union of
closed nowhere-dense sets (and has $\lambda_d$-measure zero, where
$\lambda_d$ denotes Lebesgue measure in the coordinates of~(a)). Any
$t_0\in O\setminus Z$ satisfies~(iii).

\emph{(iii) $\Rightarrow$ (ii).}
Let $A=\{\gamma\in\Lambda:t_0+\gamma\in U\}$ (finite, $0\in A$). Choose
$\delta_1>0$ so $B(t_0,\delta_1)+\gamma\subset U$ for all $\gamma\in A$.
The set $A'=\{\gamma\in\Lambda\setminus A:(B(t_0,\delta_1)+\gamma)\cap U\ne\emptyset\}$
is finite, and every $\gamma\in A'$ has $t_0+\gamma\in\R^d\setminus K$
(open). Choose $0<\delta\le\delta_1$ so
$B(t_0,\delta)+\gamma\subset\R^d\setminus K$ for all $\gamma\in A'$.
Then on $O=B(t_0,\delta)\subset U$, every $t\in O$ satisfies
$(t+\Lambda)\cap U=t+A$, so every $F\subset t+A$ containing $t$ is a
translate of a subset $F_0\subset t_0+A$ containing $t_0$, giving~(ii).

(d) Let $\pi:\R^d\to D$ denote reduction modulo $\Lambda$. The first
implication is immediate. Suppose $V_{\lambda_U}(Y)-V_{\lambda_U}(Q)>c$;
if every $t\in U\setminus Z$ had $|F_t+Y|-|F_t+Q|=c|F_t|$ for
$F_t=(t+\Lambda)\cap U$, then for $\mu=\lambda_U$ (normalized
$\lambda_d$-measure on $U$) we have $w_\gamma(x)=1/|F_x|$ whenever
$x+\gamma\in U$ (for $\lambda_d$-a.e.\ $x\in\pi(U)$, since $Z$ and hence
$\pi(Z)$ are $\lambda_d$-null), so every nonempty $F_\lambda(x)$ equals
$F_x$ and~(a) gives $V_{\lambda_U}(Y)-V_{\lambda_U}(Q)=c$, contradiction. Conversely, given $t_0$ with $(t_0+\Lambda)\cap\bd K=\emptyset$
and $|F_0+Y|-|F_0+Q|>c|F_0|$, take $O=B(t_0,\delta)$ as in~(iii)$\Rightarrow$(ii)
with $(t+\Lambda)\cap U=t+A$ on $O$, and pick a nonempty open ball
$O'\subset O\cap\intr(D+\gamma_0)$ for some $\gamma_0\in S$. If
$d\mu=\rho\,d\lambda_d$ on $U$ with $\rho>0$ $\lambda_d$-a.e., then for
$\lambda_d$-a.e.\ $x\in O'-\gamma_0\subset D$ we have
$m(x):=\min_{\gamma\in A} w_{\gamma_0+\gamma}(x)>0$. For every
$0<\lambda<m(x)$, $F_\lambda(x)=(x+\gamma_0)+A$ is a translate of $F_0$,
so the integrand in~(a) is at least $1/q$. Since
$\sigma(O'-\gamma_0)\ge\mu(O')>0$, we obtain $V_\mu(Y)-V_\mu(Q)>c$.
\end{proof}

\begin{corollary}[Singleton-coset strictness test]\label{cor:singleton-coset}
Under the hypotheses of Theorem~\ref{thm:coset-strict}(b), suppose
$c<|Y|-|Q|$ (for example, $c=m(Y)-|Q|$ and $Y$ has a compatible pair).
If there exist $v\in\bd K$ and $w\in\R^d$ such that
$(v+\Lambda)\cap U=\emptyset$, $w$ illuminates $v$, and for every
$u\in((v+\Lambda)\cap\bd K)\setminus\{v\}$ some facet slack $g_u$
vanishing at $u$ satisfies $(g_u)_{\mathrm{lin}}(w)<0$, then
Theorem~\ref{thm:coset-strict}(c)(iii) holds at $t_0=v+\varepsilon w$
for sufficiently small $\varepsilon>0$.
\end{corollary}

\begin{proof}
For small $\varepsilon>0$, $t_0=v+\varepsilon w\in U$, while every
$\gamma\in\Lambda\setminus\{0\}$ has $t_0+\gamma\notin K$ (by openness
of $\R^d\setminus K$ on the finitely many points near $K$ with
$v+\gamma\notin K$, and by
$g_{v+\gamma}(t_0+\gamma)=\varepsilon(g_{v+\gamma})_{\mathrm{lin}}(w)<0$
on $((v+\Lambda)\cap\bd K)\setminus\{v\}$). Thus
$(t_0+\Lambda)\cap\bd K=\emptyset$ and $(t_0+\Lambda)\cap U=\{t_0\}$,
whose unique nonempty subset satisfies $|F+Y|-|F+Q|=|Y|-|Q|>c$.
\end{proof}

\section{Finite-input sumsets and six-point tilings in dimension four}\label{sec:tilings}

We first record the tiling-to-sumset lemma and the doubling-modulo-$2\Lambda$
inequality connecting finite-input bounds to illumination numbers.

\begin{lemma}[Tilings and doubling modulo $2\Lambda$]\label{lem:tile-doubling}
Let $K\subset\R^d$ be a convex body with interior $U$, let $Y\subset\bd K$
be finite and nonempty, and let $F\subset U$ be a finite nonempty set.
\begin{enumerate}
\item[(a)] If $F$ satisfies the reflection hypothesis ($p-F\subset U$
  for some $p\in\R^d$) and $S=F-f_0$ ($f_0\in F$) tiles the additive
  group $\Gamma=\langle F-F\rangle$, then $|F+Y|\ge |F|\,m(Y)$.
\item[(b)] If $Y\subset y_0+\Lambda$ for a rank-$r$ discrete lattice
  $\Lambda\subset\R^d$, write $N(t)=|(t+\Lambda)\cap U|$ and
  $M=\max_{t\in\R^d} N(t)$. For any section $F=(t+\Lambda)\cap U$,
  \[
    |F+Y| \le \sum_{a\in\Lambda/2\Lambda} N\Bigl(\frac{t+y_0+a}{2}\Bigr) \le 2^r M.
  \]
  Consequently, if a maximal section $F$ ($|F|=M$) satisfies
  $|F+Y|\ge M\,m(Y)$, then $m(Y)\le 2^r$, with $m(Y)\le 2^r-1$ whenever
  at least one summand $N((t+y_0+a)/2)$ is strictly less than $M$.
\item[(c)] Every nonempty affinely independent $F\subset U$ tiles $\Gamma$
  after translation. Every nonempty section $F=(t+\Lambda)\cap U$ that
  has $|F|\le 4$, or lies on at most two parallel lines, tiles $\Gamma$
  after translation.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $S+B=\Gamma$ uniquely, so $-S-B=\Gamma$ uniquely. Partition
$Y$ into its $\Gamma$-cosets; distinct cosets give disjoint sumsets
with $F$, and $m$ is subadditive, so we may assume $Y\subset y_0+\Gamma$.
For each $c\in -S$, the class $f_0+y_0+c-B$ partitions $f_0+y_0+\Gamma$
as $c$ ranges over $-S$. For every $y\in Y$, the equation
$f_0+s+y=f_0+y_0+c-b$ is equivalent to $s+b=c+y_0-y$, which has a unique
solution $(s,b)\in S\times B$; thus $F+y$ meets each class in exactly
one point. At any output $x\in F+Y$, every $y\in Y$ with $x\in F+y$
satisfies $y+(p-x)=p-(x-y)\in p-F\subset U$, so the single direction
$p-x$ (nonzero since $y\in\bd K$) illuminates all labels contributing to
$x$. Hence each of the $|S|=|F|$ classes contains at least $m(Y)$
distinct outputs, giving $|F+Y|\ge |F|\,m(Y)$.

(b) By convexity, $F+Y\subset (t+y_0+\Lambda)\cap 2U$. Partitioning
$t+y_0+\Lambda$ modulo $2\Lambda$ and dividing each part by $2$ maps the
part in $t+y_0+a+2\Lambda$ bijectively into $((t+y_0+a)/2+\Lambda)\cap U$,
whose size is $N((t+y_0+a)/2)\le M$. Since $|\Lambda/2\Lambda|=2^r$,
summing over $a\in\Lambda/2\Lambda$ yields the stated bounds; if
$|F+Y|\ge M\,m(Y)$ and some summand is $<M$, then $M\,m(Y)<2^r M$, so
$m(Y)\le 2^r-1$ by integrality.

(c) To tile $\Gamma$ by $S=F-f_0$ ($0\in S$), it suffices to find a
homomorphism $\phi:\Gamma\to G$ onto a group $G$ of order $|S|$ taking
distinct values on $S$, with complement $B=\ker\phi$. If $F$ is affinely
independent, $S\setminus\{0\}$ freely generates $\Gamma$, so mapping it
bijectively to the nonzero residues modulo $|S|$ works. Because
$F=(t+\Lambda)\cap U$ is a full convex lattice section, its intersection
with any line through two of its points is a consecutive arithmetic
progression along the primitive lattice step $v$. A single line maps
$v\mapsto 1\bmod |S|$. On two distinct parallel lines with row lengths
$m_1,m_2$ (not both $1$), translate $0$ to the start of the first row;
the primitive step $v$ and the displacement $w$ between row starts are
independent and generate $\Gamma$, so sending $v\mapsto 1$ and
$w\mapsto m_1$ modulo $m_1+m_2$ maps $S$ bijectively onto
$\Z/(m_1+m_2)\Z$. For $|F|\le 4$, the only remaining case is four
coplanar points with no three collinear, where $\Gamma$ has rank $2$; no
two points of $S$ can coincide modulo $2\Gamma$ (their midpoint would be
a third collinear lattice point in $F$), so $S$ represents all four
cosets of $\Gamma/2\Gamma$.
\end{proof}

\subsection{Planar inputs up to size six (Proof of Theorem~\ref{thm:finite-inputs}(a))}

\begin{proof}[Proof of Theorem~\ref{thm:finite-inputs}(a)]
Empty cases and $|F|=1$ are immediate. First suppose $F\subset U$ is
collinear of diameter $L>0$. Partition $Y$ among lines parallel to $F$;
distinct lines yield disjoint sumsets with $F$, and $m$ is subadditive.
On one such line, greedily group the labels in increasing order by
placing the first remaining label together with every remaining label at
distance at most $L$ from it, then repeating. Each group lies in a
segment of length at most $L$, which translates into $\conv(F)\subset U$,
giving a single illuminating direction for the group. The translates of
$F$ by the initial labels of distinct groups are pairwise disjoint
(their starting points are separated by more than $L$), so each group
contributes $|F|$ disjoint sums, giving $|F+Y|\ge |F|\,m(Y)$.

Now suppose $F\subset U$ is noncollinear of affine dimension $2$ and
$3\le k:=|F|\le 6$. Let $W=\lin(F-F)$. Partition $Y$ among affine planes
parallel to $W$; again distinct planes give disjoint sumsets and $m$ is
subadditive, so assume $Y$ lies in one plane parallel to $W$. Retain
only the vertices $Z=\vertset(\conv Y)$, which preserves $m(Z)=m(Y)$.
Set $n=|Z|$ and $s=|F+Z|$.

If $m(Z)=1$, the claim is trivial. If $m(Z)\ge 2$, fix $q\in Z$, reserve
the $k$ sums $F+q$, and for each $t\in F$ let $a(t)$ be the first label
of $Z$ (in a fixed linear order) not illuminated by $t-q$. Each output
$t+a(t)$ lies outside $U+q$, hence outside $F+q$. Moreover, these $k$
outputs are pairwise distinct: if $t_1+a_1=t_2+a_2$, then
$t_2-q=t_1-q+a_1-a_2$; separating the ray $a_1+\R_{>0}(t_1-q)$ from $U$
gives a supporting affine slack $g$ of $K$ at $a_1$ with
$g_{\mathrm{lin}}(t_1-q)\le 0$, whence
$g_{\mathrm{lin}}(t_2-q)\le g(a_1)-g(a_2)\le 0$, so $t_2-q$ also fails
to illuminate $a_1$; by symmetry $a_1$ and $a_2$ are both missed at both
$t_1$ and $t_2$, forcing $a_1=a_2$ and $t_1=t_2$. This proves $s\ge 2k$,
settling $m(Z)=2$. If $m(Z)\ge 3$ and $Z$ has an incompatible pair
$q_1,q_2$, then $(U+q_1)\cap(U+q_2)=\emptyset$ (so $F+q_1$ and $F+q_2$
are disjoint), and taking for each $t\in F$ the first label of $Z$
missed by both $t-q_1$ and $t-q_2$ yields $k$ further distinct outputs
outside $(U+q_1)\cup(U+q_2)$, giving $s\ge 3k$.

In the plane of $\conv(Z)$, Lemma~\ref{lem:planar-poly}(a) provides a
relative cover of $\conv(Z)$ by at most $4$ directions (at most $3$
unless $\conv(Z)$ is a parallelogram). Every relative cover lifts to an
ambient cover of $Z$ in $K$ by tilting: pick a common step into
$\relint(\conv Z)$, fix $p\in U$ and $w\in\aff(Z)$, and add
$\varepsilon(p-w)$ with $\varepsilon>0$ small, exactly as in
Lemma~\ref{lem:height-descent}(c). Hence $m(Z)\le 4$. If $m(Z)=4$, then
$\conv(Z)$ must be a parallelogram (so $n=4$), and no two vertices of
$Z$ can be compatible in $K$ (covering a compatible pair by one
direction and the remaining two vertices individually would give
$m(Z)\le 3$); hence the four translates $U+z$ ($z\in Z$) are pairwise
disjoint, giving $s=4k$. Thus the cases already settled leave only
$m(Z)=3$ with every pair in $Z$ compatible. In particular $n\ge 5$ (if $n\le 4$, pairing compatible
vertices gives $m(Z)\le 2$), and when $n=5$ no three vertices of $Z$ can
share a light (the other two would share a second light, giving
$m(Z)\le 2$).

Let $d_x$ be the number of representations of $x\in F+Z$, and let
$B=\sum_{x\in F+Z}\binom{d_x}{2}$ be the number of unordered colliding
pairs of representations. Every vertex $z\in Z$ has a private output
(expose $z$ on $Z$ by a linear functional perturbed to have a unique
maximizer on $F$), so at least $n$ sums have $d_x=1$. Using
$\binom{d}{2}\ge 2d-3$ for all integers $d\ge 1$ (with a surplus of $1$
at $d=1$ and strict inequality for $d\ge 4$), summing over $x\in F+Z$
yields
\begin{equation}\label{eq:planar-3s}
  3s \ge 2kn + n - B.
\end{equation}
For $n=5$: at each $f\in F$, draw a directed edge $b\to a$ ($a\ne b$ in
$Z$) whenever $f+a-b\in F$. Since $f-b$ illuminates $b$ together with
every head $a$ (as $a+(f-b)=f+a-b\in F\subset U$) and no three labels
share a light, every $b\in Z$ has outdegree at most $1$ at each $f\in F$.
Thus at most $5$ arrows occur at each $f\in F$, and each colliding pair
contributes exactly $2$ arrows across all $f\in F$, giving
$2B\le 5k$. For $3\le k\le 5$, \eqref{eq:planar-3s} gives
$3s\ge 10k+5-\lfloor 5k/2\rfloor>9k-3$, hence $s\ge 3k$. For $k=6$,
every vertex $f$ of $\conv(F)$ (at least $3$ exist since $F$ is
noncollinear) admits a linear functional uniquely maximized at $f$ on $F$
and taking distinct values on $Z$; every arrow $b\to a$ at $f$ strictly
decreases this functional, so the minimum label has outdegree $0$ and at
most $4$ arrows occur at $f$. Thus $2B\le 30-3$, so $B\le 13$, and
\eqref{eq:planar-3s} gives $3s\ge 65-13=52>51$, so $s\ge 18$.

For $n\ge 6$, observe that any two distinct translates $f_1+Z$ and
$f_2+Z$ share at most $2$ points: a shared point yields an oriented
chord of the convex polygon $\conv(Z)$ with displacement $f_2-f_1$; any
parallel line meets $\conv(Z)$ in a single chord, and three distinct parallel chords of the same length would yield, by
convex interpolation between the two outer chords, a segment of that
same length inside the middle parallel section; since the middle chord
has vertex endpoints, it must coincide with that entire section, so its
endpoints are proper convex combinations of the endpoints of the two
outer chords, contradicting extremality. Therefore $B\le 2\binom{k}{2}=k(k-1)$. For
$3\le k\le 5$ and $n\ge 6$, \eqref{eq:planar-3s} gives
$3s\ge 12k+6-k(k-1)>9k$, so $s\ge 3k$. For $k=6$ and $n\ge 7$,
$B\le 30$ and~\eqref{eq:planar-3s} gives $3s\ge 13n-30\ge 61>51$, so
$s\ge 18$.

It remains only to prove the standalone planar statement for $k=n=6$:
for any six points $F\subset\R^2$ and the vertices $Z$ of a convex
hexagon, $|F+Z|\ge 18$.

\emph{Case 1: some line contains at least three points of $F$.}
Choose horizontal coordinates along a line containing the maximum number
$a\ge 3$ of collinear points of $F$. Let $b\ge 3$ be the number of
horizontal rows of $Z$ (each of size $1$ or $2$). Pairing the chosen
$F$-row with every $Z$-row, each lower $F$-row with the bottom $Z$-row,
and each higher $F$-row with the top $Z$-row produces distinct vertical
levels, and two horizontal rows of sizes $i,j$ sum to at least $i+j-1$
points. Hence
\begin{equation}\label{eq:row-bound}
  s \ge 6 + (a-1)b + (6-a) = 12 - a + (a-1)b.
\end{equation}
Each non-chosen $F$-row paired with a $2$-point extreme $Z$-row adds $1$
to~\eqref{eq:row-bound}. Moreover, adding an $a$-point row to a $2$-point
row of length $\ell$ yields the minimum $a+1$ sums only when the
$a$-point row is an arithmetic progression of step $\ell$.

If $b\ge 5$, \eqref{eq:row-bound} gives $s\ge 12-a+5(a-1)=4a+7\ge 19$.
If $b=3$, all three $Z$-rows have size $2$, and by the chord bound their
three lengths cannot all be equal, so the chosen $F$-row gets at least
one extra sum above $a+1$. For $a\ge 4$ this gives
$s\ge (12-a+3(a-1))+1=2a+10\ge 18$; for $a=3$ with at least two other
$F$-rows, the extreme-row bonuses add at least $2$, giving
$s\ge 15+1+2=18$. If $a=3$ and $F$ consists of two $3$-point rows, the
baseline plus one extreme-row bonus is $16$. If either $F$-row yields at
least two extra sums over its three pairings with $Z$-rows, $s\ge 18$.
Otherwise both $F$-rows are arithmetic progressions of the same step
(the unique length occurring twice among the $Z$-rows). Pairing the
lower $F$-row with all $Z$-rows up to and including the exceptional-length
row, and the upper $F$-row with all $Z$-rows starting at that row, yields
$4$ distinct vertical levels with at least $4$ sums each plus $2$ bonuses
from the exceptional-length row, giving $s\ge 18$.

If $b=4$, \eqref{eq:row-bound} gives $s\ge 3a+8\ge 20$ for $a\ge 4$. For
$a=3$, suppose $s\le 17$; then equality holds in~\eqref{eq:row-bound}
(which equals $17$). Thus the two double rows of $Z$ have the same
length and the chosen $F$-row is an arithmetic progression of that step.
Orient vertically so some other $F$-row lies above the chosen one, and
let $R$ be the nearest $F$-row above it (at height $\delta>0$). The top
$Z$-row must be a singleton (else an extreme-row bonus gives $s\ge 18$).
Normalize the chosen $F$-row to $\{0,1,2\}\times\{0\}$, and write the
four $Z$-heights as $h_0<h_1<h_2<h_3$. The three heights $h_i+\delta$
($i=0,1,2$) lie strictly between $h_0$ and $h_3+\delta$, so equality
forces $h_i+\delta=h_{i+1}$ for $i=0,1,2$ (equally spaced heights) and
$R+(Z\text{-row }i)\subseteq (\text{chosen row})+(Z\text{-row }i+1)$
for $i=0,1,2$. After a shear fixing $\{0,1,2\}\times\{0\}$ and a
horizontal translation of $Z$, both double rows of $Z$ have horizontal
coordinates $\{0,1\}$. Picking any horizontal coordinate $d$ of $R$, the
three containments force the horizontal coordinates of each successive
$Z$-row to equal those of the previous row plus $d$ modulo $1$. Because
the two double rows lie among the first three levels ($h_0,h_1,h_2$),
either they are consecutive (forcing $d\in\Z$) or they are levels $h_0$
and $h_2$ (forcing $2d\in\Z$). The top singleton (at $h_3$) must have
coordinate strictly in $(0,1)$, otherwise an endpoint of the higher
double row would lie in the convex hull of the lower double row, the top
singleton, and the other endpoint. Hence $d\notin\Z$, so the double rows
are $h_0$ and $h_2$, the top singleton is at $1/2$, and the middle
singleton (at $h_1$) has half-integral nonintegral coordinate outside
$[0,1]$ (by extremality), hence at distance $\ge 1/2$ from $[0,1]$.
Interpolating the middle singleton (at $h_1$) and the top singleton (at
$h_3$) to level $h_2$ produces a point in $(-\infty,0]\cup[1,\infty)$,
which together with the opposite endpoint of $[0,1]$ contradicts
extremality of the corresponding endpoint at $h_2$.

\emph{Case 2: no three points of $F$ are collinear.}
For each nonzero displacement $v$ up to sign, let $r_S(v)$ count its
occurrences among unordered pairs of $S$, so $B=\sum_v r_F(v)r_Z(v)$.
For any $6$-point set $S$ with no collinear triple and $r_S(v)\le 2$ for
all $v$, each repeated displacement corresponds to a parallelogram on four points
of $S$, which uses $4$ unordered pairs of $S$ as its two pairs of
parallel sides; since $r_S\le 2$, no unordered pair can be reused as a
side of a second parallelogram (that would give $r_S\ge 3$), so among
the $\binom{6}{2}=15$ unordered pairs of $S$ there are at most
$\lfloor 15/4\rfloor=3$ parallelograms (so at most $6$ repeated
displacements)
and $\sum_v r_S(v)^2\le 6\cdot 4+3\cdot 1=27$. At equality ($3$
parallelograms), no two parallelograms can share $3$ points (two
completions of a triple would make one vertex the midpoint of the other
two), so every two share exactly $2$ points, no point lies in all three
(by inclusion--exclusion), and the three pairwise intersections partition
$S$ into three pairs. No pair can be a side in two parallelograms (else
$r_S(v)\ge 3$), and each parallelogram uses $0$ or $2$ of its two
intersection pairs as diagonals, so some pair must be a diagonal in both
parallelograms containing it; their common midpoint makes $S$ centrally
symmetric.

If $r_F\le 2$ everywhere, Cauchy--Schwarz gives $B\le 27$. By
\eqref{eq:planar-3s} ($3s\ge 78-B$), $s\le 17$ forces $B=27$ and equality
in Cauchy--Schwarz, so $F$ and $Z$ are both centrally symmetric with
identical displacement multiplicities $r_F=r_Z$, hence identical
difference sets $F-F=Z-Z$. Centering both at the origin gives
$2F,2Z\subseteq F-F=Z-Z\subseteq\conv(2F)=\conv(2Z)$; since $Z$ has six
vertices, $F=Z$. Then $0$ has $6$ representations in $F+Z$, making
\eqref{eq:planar-3s} strict ($d_0=6\implies\binom{6}{2}=15>9=2\cdot 6-3$),
contradiction.

Finally, if some $v$ has $r_F(v)\ge 3$, absence of collinear triples
makes $F$ the sum of a noncollinear triple $T$ and $\{0,v\}$. Then $v$
has multiplicity $3$, the three differences of $T$ have multiplicity $2$
each, and the remaining six displacements have multiplicity $1$: an
extra coincidence would make $v$ or $2v$ a difference of two elements of
$T-T$, which up to sign has the form $a-b$, $2(a-b)$, or $2a-b-c$
($a,b,c\in T$ distinct; for the other sign replace $(T,v)$ by $(T+v,-v)$); the first two force coincident or collinear
points, while $v=2a-b-c$ puts $a=(b+v+c)/2$ and $2v=2a-b-c$ puts
$a=(b+v+c+v)/2$, all collinear triples. The six largest values of $r_F$
thus sum to $3+2+2+2+1+1=11$. Since $Z$ has at most $6$ displacements
with $r_Z=2$ and the rest have $r_Z=1$, we obtain
$B\le \sum_v r_F(v)+11=15+11=26$, and~\eqref{eq:planar-3s} gives
$3s\ge 78-26=52>51$, so $s\ge 18$.
\end{proof}

\subsection{Five reflected inputs (Proof of Theorem~\ref{thm:finite-inputs}(b))}

\begin{proof}[Proof of Theorem~\ref{thm:finite-inputs}(b)]
Empty cases are immediate. Let $1\le|F|\le 5$ with $p-F\subset U$ and $Y\ne\emptyset$. Replace $Y$ by $Z=\vertset(\conv Y)$,
preserving $m(Z)=m(Y)$. By Theorem~\ref{thm:finite-inputs}(a), we may
assume $\aff(F)$ has dimension at least $3$; by
Lemma~\ref{lem:tile-doubling}(a),(c), we may assume $F$ is not affinely
independent, leaving only $|F|=5$ of affine dimension $3$.

If $F$ has a repeated nonzero ordered difference, equating its two
occurrences gives either a $3$-term arithmetic progression or a
parallelogram. Translating one point to zero, $S=F-f_0$ is either
$\{0,v,2v,u,w\}$ or $\{0,u,v,u+v,w\}$, where the three named vectors are
linearly independent by affine dimension $3$. Sending $(v,u,w)\mapsto(1,3,4)$
in the first case or $(u,v,w)\mapsto(1,2,4)$ in the second case defines
a homomorphism $\Gamma=\langle S\rangle\to\Z/5\Z$ mapping $S$ bijectively
onto $\Z/5\Z$. Hence $S$ tiles $\Gamma$ and Lemma~\ref{lem:tile-doubling}(a)
gives $|F+Z|\ge 5m(Z)$.

Otherwise all nonzero ordered differences in $F$ are distinct, so
$|(F+z)\cap(F+w)|\le 1$ for all distinct $z,w\in Z$. Every $z\in Z$ has
a private output in $F+z$ (by generic exposure of $z$ on $Z$). Delete
one private output from each $F+z$. The surviving $4$-element sets form
the edges of a linear $4$-uniform hypergraph $\mathcal{H}$ with
$n=|Z|$ edges and $v=|F+Z|-n$ vertices. By the transversal theorem of
Henning and Yeo~\cite[Theorem~7]{HenningYeo2018},
$\mathcal{H}$ has a transversal $X$ of size at most
$(v+n)/5=|F+Z|/5$. For each $x\in X$, the single direction $p-x$
illuminates every $z\in Z$ with $x\in F+z$; since $X$ hits every edge,
$m(Z)\le |X|\le |F+Z|/5$, proving $|F+Y|\ge 5m(Y)$.
\end{proof}

\subsection{Classification of six-point tilings in affine dimension four (Proof of Theorem~\ref{thm:finite-inputs}(c))}

We prove the positive tiling theorem and the exact non-tiling theorem
separately.

\begin{theorem}[Cyclic tilings outside balanced triangles]\label{thm:rank4-tile}
Let $F=\{f_1,\dots,f_6\}$ be a six-element subset of a real vector space
having affine dimension $4$, and let $\Gamma=\langle F-F\rangle$. Either
$F$ is affinely equivalent to the balanced-triangles
configuration~\eqref{eq:balanced-tri}, or $S=F-f_6$ tiles $\Gamma$ via a
surjective homomorphism onto $\Z/6k\Z$ for an explicit $k\ge 1$.
\end{theorem}

\begin{proof}
Set $S=F-f_6=\{v_1,\dots,v_5,0\}$ ($v_i=f_i-f_6$) and consider the
surjection $\pi:\Z^5\to\Gamma$, $e_i\mapsto v_i$. Since
$\dim\lin(S)=4$, $\ker\pi$ has rank at most $1$. If $\ker\pi=\{0\}$,
then $\Gamma\cong\Z^5$ is free on $v_1,\dots,v_5$, and sending
$v_i\mapsto i\bmod 6$ maps $S$ bijectively onto $\Z/6\Z$, tiling $\Gamma$.

Otherwise $\ker\pi$ has rank $1$ and is saturated in $\Z^5$ (as $\Gamma$
is torsion-free), hence is generated by a primitive vector
$(a_1,\dots,a_5)\in\Z^5$. Putting $a_6=-\sum_{i=1}^5 a_i$ gives
$\sum_{i=1}^6 a_i=0$, $\sum_{i=1}^6 a_i f_i=0$, and
$\gcd(a_1,\dots,a_6)=1$. Note that $a_1,\dots,a_6$ cannot have four
zeros (the remaining two coprime entries would be $\pm 1$, forcing two
points of $F$ to coincide).

We use the following \emph{cyclic tiling criterion}: if $k\ge 1$ and
$T\subset\Z/6k\Z$ is a $6$-element subset with $T+B=\Z/6k\Z$ uniquely
for some $B\subset\Z/6k\Z$ and $1\in T-T$, and there exists a bijection
$c:\{1,\dots,6\}\to T$ with
\begin{equation}\label{eq:mod6k}
  \sum_{i=1}^6 a_i c_i \equiv 0 \pmod{6k},
\end{equation}
then $S$ tiles $\Gamma$. Indeed, $\tilde{\phi}(e_i)=c_i-c_6\pmod{6k}$
satisfies $\tilde{\phi}(a_1,\dots,a_5)=\sum_{i=1}^6 a_i c_i\equiv 0$,
so it descends to $\phi:\Gamma\to\Z/6k\Z$ with $\phi(S)=T-c_6$
bijectively; $1\in T-T\subseteq\operatorname{im}\phi$ makes $\phi$
surjective, and lifting each $b\in B$ to $\tilde{b}\in\Gamma$ gives the
unique tiling $S+(\ker\phi+\{\tilde{b}:b\in B\})=\Gamma$.

For a $3$-element multiset $M$ in $\Z/3\Z$, let $\Sigma(M)\subseteq\Z/3\Z$
be the set of residues $\sum_{m\in M} m\,\sigma(m)\bmod 3$ over
bijections $\sigma:M\to\{0,1,2\}$. Direct check gives
$\Sigma(\{r,r,r\})=\{0\}$, $\Sigma(\{0,1,2\})=\{1,2\}$, and
$\Sigma(\{r,r,s\})=\Z/3\Z$ for $r\ne s$. Hence for any partition
$\{1,\dots,6\}=E\sqcup O$ into two triples, $0\in\Sigma(E)+\Sigma(O)$
\emph{unless} one triple is constant $\{r,r,r\}$ and the other is
$\{0,1,2\}$ modulo $3$.

Let $k_{\mathrm{odd}}$ count the odd entries among $a_1,\dots,a_6$. Since
$\sum a_i=0$ and $\gcd(a_1,\dots,a_6)=1$, $k_{\mathrm{odd}}\in\{2,4,6\}$.

\emph{Case 1: $k_{\mathrm{odd}}=4$.} Take $k=1$, $T=\Z/6\Z\cong\Z/2\Z\times\Z/3\Z$.
Any partition $\{1,\dots,6\}=E\sqcup O$ into two triples each containing
two odd and one even entry satisfies~\eqref{eq:mod6k} modulo $2$
(setting the mod-$2$ coordinate of $c_i$ to $0$ on $E$ and $1$ on $O$). By the mod-$3$ check, it
also satisfies~\eqref{eq:mod6k} modulo $3$ unless the six residues mod $3$
are $\{r,r,r,r,r+1,r+2\}$ and $r+1,r+2$ fall in the same half. In that
pattern we always separate $r+1$ and $r+2$ into different halves while
keeping two odds and one even in each half (if both are even, they go to
different halves; if both are odd, split the four odds as
$\{r,r+1\}\sqcup\{r,r+2\}$; if one is even and one is odd, pair the odd
one with the other even entry $\equiv r$). Thus~\eqref{eq:mod6k} holds
modulo $6$.

\emph{Case 2: $k_{\mathrm{odd}}=2$.} Relabel so $a_1,a_2,a_3,a_4$ are
even and $a_5,a_6$ are odd. Trying $k=1$, $O=\{5,6,j\}$,
$E=\{1,2,3,4\}\setminus\{j\}$ ($j\in\{1,2,3,4\}$) satisfies
\eqref{eq:mod6k} modulo $2$. Failure modulo $3$ for every $j$ forces
$a_1\equiv a_2\equiv a_3\equiv a_4\equiv w\pmod 3$ and
$\{a_5,a_6\}\equiv\{w+1,w-1\}\pmod 3$ (if $a_5\equiv a_6\equiv u$, then
$O$ is never $\{0,1,2\}$, and picking $j$ with $a_j\not\equiv u$ succeeds;
if $a_5\not\equiv a_6$ with third residue $w$, $O$ is never constant,
and unless all four $a_1,\dots,a_4\equiv w$, picking $j$ with
$a_j\not\equiv w$ succeeds). In this remaining subcase, put
$A=a_1+a_2+a_3+a_4$. Since $a_1,\dots,a_4$ are not all zero and
$\sum_{j=1}^4(A-a_j)=3A$, some $j\in\{1,2,3,4\}$ has $A-a_j\ne 0$
(nonzero and even). Set $k=|A-a_j|/2\ge 1$ and
$\sigma=\operatorname{sgn}(A-a_j)\in\{\pm 1\}$, so $A-a_j=2k\sigma$. Take
\[
  T_k = \{0,1,2k,2k+1,4k,4k+1\}\subset\Z/6k\Z, \qquad B=\{0,2,4,\dots,2k-2\},
\]
which satisfies $T_k+B=\Z/6k\Z$ uniquely and $1\in T_k-T_k$. Map
$S_1=\{1,2,3,4\}\setminus\{j\}$ bijectively onto $\{1,2k+1,4k+1\}$ by
$c_i=1+2kq_i$ ($\{q_i:i\in S_1\}=\{0,1,2\}$ arbitrarily) and map
$\{5,6,j\}$ bijectively onto $\{0,2k,4k\}$ by $c_i=2kq_i$. Then
\[
  \sum_{i=1}^6 a_i c_i = 2k\Bigl(\sigma + \sum_{i\in S_1} a_i q_i + \sum_{i\in\{5,6,j\}} a_i q_i\Bigr).
\]
Modulo $3$, $\sum_{i\in S_1} a_i q_i\equiv w(0+1+2)\equiv 0$, while
$\{a_5,a_6,a_j\}\equiv\{0,1,2\}$ hits $-\sigma\in\{+1,-1\}$ for a
suitable bijection on $\{5,6,j\}$. Thus $6k\mid\sum_{i=1}^6 a_i c_i$.

\emph{Case 3: $k_{\mathrm{odd}}=6$.} For any even integer $k\ge 2$, take
\[
  T_k^* = \{0,1,2,3k,3k+1,3k+2\}\subset\Z/6k\Z, \qquad B=\{0,3,6,\dots,3k-3\},
\]
satisfying $T_k^*+B=\Z/6k\Z$ uniquely and $1\in T_k^*-T_k^*$. For any
partition $\{1,\dots,6\}=R_0\sqcup R_1\sqcup R_2$ into three pairs
($|R_t|=2$), assign the two indices of $R_t$ to $\{t,t+3k\}$
($c_i=t+3kq_i$, with $q_i=1$ on three indices) and put
$D=\sum_{i\in R_1} a_i + 2\sum_{i\in R_2} a_i$. Since all $a_i$ are odd,
$D$ is even and $\sum a_i q_i$ is odd, so
$\sum_{i=1}^6 a_i c_i\equiv D+3k\pmod{6k}$. Whenever $3\mid D$ and
$D\ne 0$, we have $6\mid D$, so $k=|D|/3\ge 2$ is even and
$D+3k\equiv 0\pmod{6k}$, giving a tiling.

Some partition always achieves $D\equiv 0\pmod 3$: shifting all $a_i$ by
a constant changes $D$ by a multiple of $6$, and since $\sum a_i\equiv 0\pmod 3$,
the residues mod $3$ up to shift are $\{0,0,0,0,0,0\}$,
$\{0,0,0,0,1,2\}$ ($R_1=\{1,2\}$), $\{0,0,0,1,1,1\}$ ($R_t=\{0,1\}$), or
$\{0,0,1,1,2,2\}$ ($R_0=\{0,0\}, R_1=R_2=\{1,2\}$), all giving
$D\equiv 0\pmod 3$.

Suppose every partition with $D\equiv 0\pmod 3$ has $D=0$. Picking one
such partition $R_0\sqcup R_1\sqcup R_2$ and swapping $R_1,R_2$ gives
$D'\equiv -D\equiv 0\pmod 3$, hence $D'=0$, which together with
$\sum a_i=0$ forces $\sum_{R_0} a_i=\sum_{R_1} a_i=\sum_{R_2} a_i=0$.
Thus $\{a_1,\dots,a_6\}=\{x,-x,y,-y,z,-z\}$ for odd positive integers
$x,y,z$ with $\gcd(x,y,z)=1$. Now test alternative partitions:
\begin{itemize}
\item if two of $x,y,z$ (say $u,v$, third $w$) satisfy $u\equiv -v\pmod 3$,
  take $R_0=\{w,-w\}, R_1=\{u,v\}, R_2=\{-u,-v\}$: then
  $D=-(u+v)\equiv 0\pmod 3$ and $D<0$, contradiction;
\item if two distinct entries $u\ne v$ satisfy $u\equiv v\pmod 3$, take
  $R_0=\{w,-w\}, R_1=\{u,-v\}, R_2=\{-u,v\}$: then
  $D=v-u\equiv 0\pmod 3$ and $D\ne 0$, contradiction.
\end{itemize}
Hence at most one of $x,y,z$ is $0\pmod 3$, and all entries not
divisible by $3$ are equal. If $x\equiv 0\pmod 3$ and $y=z\not\equiv 0\pmod 3$,
take $R_0=\{-y,-y\}, R_1=\{-x,y\}, R_2=\{x,y\}$, giving
$D=x+3y\equiv 0\pmod 3$ and $D>0$, contradiction. Therefore
$x=y=z$, so $\gcd(x,y,z)=1$ forces $x=y=z=1$, which is the
balanced-triangles relation~\eqref{eq:balanced-tri}.
\end{proof}

\begin{theorem}[Non-tiling of balanced triangles]\label{thm:balanced-nontile}
Let $F=\{a_1,a_2,a_3,b_1,b_2,b_3\}$ be a six-element subset of a real
vector space satisfying $a_1+a_2+a_3=b_1+b_2+b_3$. Translate one point
to zero and let $\Gamma=\langle F-F\rangle$. Then $F$ does not tile
$\Gamma$ by translations (even with a nonperiodic complement).
\end{theorem}

\begin{proof}
Suppose $F$ tiles $\Gamma$ with complement indicator $g:\Gamma\to\{0,1\}$.
For $u\in\Gamma$, write $(T_u h)(x)=h(x-u)$. Let $A=\sum_{i=1}^3 T_{a_i}$,
$B=\sum_{i=1}^3 T_{b_i}$, $P=A+B$, and $J=T_{a_1}T_{a_2}T_{a_3}=T_{b_1}T_{b_2}T_{b_3}$.
Write $A^*,B^*,P^*$ for the reversed-shift sums ($T_{-u}$). All these
operators commute, and $Pg=1$ identically on $\Gamma$.

The first step is an instance of the dilation lemma for tilings, which goes
back to Tijdeman~\cite{Tijdeman} in dimension one. For tilings of $\Z^d$ and
multipliers coprime to the number of points of the tile, here $5$ and $6$, see
Greenfeld and Tao~\cite[Remark~3.2]{GreenfeldTao}. We include the short argument.
Set $P_5=\sum_{i=1}^3(T_{a_i}^5+T_{b_i}^5)$. By the binomial theorem
modulo $5$, $P_5\equiv P^5\pmod 5$ as integer-coefficient shift
operators. Thus $P_5 g$ is a nonnegative integer-valued function on
$\Gamma$ congruent modulo $5$ to $P^5 g=P^4(1)=6^4\equiv 1\pmod 5$, so
$P_5 g\ge 1$ everywhere. On the other hand $P(P_5 g)=P_5(Pg)=6$, and a
sum of six translates of a function bounded below by $1$ equals $6$ only
if the function is identically $1$. Hence $P_5 g=1$. Setting $f=g-1/6$
gives $Pf=P_5 f=0$.

Because $\Gamma$ is finitely generated and torsion-free, $\Gamma\cong\Z^r$
for some finite $r$. Take boxes $[-N,N]^r$ in a $\Z$-basis of $\Gamma$;
by boundedness and a diagonal subsequence on the countable set of
products of pairs of translates of $f$ and the constant $1$, the box
averages converge along a subsequence $N_j\to\infty$, defining a
positive semidefinite inner product $\langle\cdot,\cdot\rangle$ on the
real span of translates of $f$ and $1$. Quotient by vectors of norm
zero. Since shifting changes a box by a vanishing boundary fraction, the
operators $T_u$ are isometries with adjoints $T_u^*=T_{-u}$. In this
inner product space, $\|P^* f\|^2=\langle PP^* f,f\rangle=\langle P^*Pf,f\rangle=0$,
so $Bf=-Af$ and $B^*f=-A^*f$ (and by commutation, $B=-A$ and $B^*=-A^*$
in every polynomial in the shifts applied to $f$).

For three commuting variables with elementary symmetric polynomials
$X,Y,J$, Newton's identities ($p_0=3, p_1=X, p_2=X^2-2Y$,
$p_j=Xp_{j-1}-Yp_{j-2}+Jp_{j-3}$) yield the fifth power sum
\[
  p_5 = X^5 - 5X^3 Y + 5XY^2 + 5X^2 J - 5YJ.
\]
For $\{T_{a_i}\}$ the elementary symmetric polynomials are $(A,JA^*,J)$,
and for $\{T_{b_i}\}$ they are $(B,JB^*,J)$. Substituting into $P_5 f=0$
and using $B=-A$, $B^*=-A^*$, the terms $X^5$, $XY^2$, and $YJ$ (which
change sign under $(X,Y,J)\mapsto(-X,-Y,J)$) cancel in pairs, leaving
\[
  0 = P_5 f = 10 J A^2 (1 - AA^*) f.
\]
Put $D=AA^*$. Because $J$ is an invertible shift and
$\|A^2 v\|^2=\langle (A^*)^2 A^2 v,v\rangle=\langle D^2 v,v\rangle=\|Dv\|^2$
for every vector $v$, taking $v=(1-D)f$ yields $D(1-D)f=0$. Hence $Df$
is orthogonal to $f-Df$, giving
\[
  \|Af\|^2 = \langle Df,f\rangle = \langle D^2 f,f\rangle = \|Df\|^2 \le \|f\|^2.
\]
However, $Pg=1$ and translation invariance give $\langle g,1\rangle=1/6$,
and since $g\in\{0,1\}$ we have $\|f\|^2=\frac{1}{6}(1-\frac{1}{6})=5/36$.
Meanwhile $Ag$ and $Bg$ are nonnegative integer-valued functions summing
to $Pg=1$, so $Ag\in\{0,1\}$ as well; thus $Af=Ag-1/2$ takes only the
values $\pm 1/2$, giving $\|Af\|^2=1/4>5/36$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-inputs}(c)]
For $|F|=6$ of affine dimension $5$, $F$ is affinely independent and
Lemma~\ref{lem:tile-doubling}(a),(c) gives $|F+Y|\ge 6m(Y)$. For affine
dimension $4$ outside~\eqref{eq:balanced-tri},
Theorem~\ref{thm:rank4-tile} and Lemma~\ref{lem:tile-doubling}(a) give
$|F+Y|\ge 6m(Y)$. The exact tiling characterization in affine dimension
$4$ combines Theorems~\ref{thm:rank4-tile} and~\ref{thm:balanced-nontile}.
\end{proof}

\section{Short additive relations and local paired colorings}\label{sec:local}

This section proves Theorem~\ref{thm:finite-inputs}(d), establishing both
the length-$23$ short-relation criterion for six inputs with distinct
nonzero ordered differences and the fifteen hereditary paired-coloring
tests for balanced triangles.

\subsection{Short relations of length at most \texorpdfstring{$23$}{23} (Proof of Theorem~\ref{thm:finite-inputs}(d)(i))}

\begin{proof}[Proof of Theorem~\ref{thm:finite-inputs}(d)(i)]
Suppose $F\subset U$ has $|F|=6$, all nonzero ordered differences in $F$
are distinct, and $p-F\subset U$. For any subset $Z\subset Y$ and any
output $x\in F+Z$, let $B_x=\{z\in Z : x-z\in F\}$; every shared output
($|B_x|\ge 2$) provides a single illuminating direction $p-x$ serving
all of $B_x$. Join two distinct labels in the \emph{overlap graph} when
they share an output. Distinct differences ensure that every pair of
labels belongs to at most one $B_x$ (linearity).

Suppose for contradiction that $|F+Y|<6m(Y)$, and choose an
inclusion-minimal failing subfamily $Z\subseteq Y$. Set $n=|Z|$,
$m=m(Z)$, $s=|F+Z|$, and $D=6m-s\ge 1$. The overlap graph on $Z$ is
connected (disconnected components give disjoint sumsets and subadditive
$m$), so $Z$ lies in a single translate of $\lin(F-F)$. Every $z\in Z$
is critical for illumination ($m(Z\setminus\{z\})=m-1$) and is a vertex
of $\conv(Z)$.

Form the finite hypergraph whose vertices are all nonempty subsets of
$Z$ that equal the exact set of labels illuminated by some direction,
and whose hyperedges are $E_z=\{\text{patterns containing }z\}$ for
$z\in Z$. This hypergraph has no isolated vertices, no empty edges, no
edge contained in another (by criticality), is connected (every overlap
edge gives intersecting hyperedges via $p-x$), and is $\tau$-critical
with transversal number $m$. By a theorem of Stehl\'ik~\cite{Stehlik2006}, a
connected $\tau$-critical hypergraph with transversal number $\tau$ has at least
$2\tau-1$ edges. Hence
\begin{equation}\label{eq:stehlik-L}
  L := n - 2m + 1 \ge 0.
\end{equation}

Let $p_z$ count private outputs at $z$ ($|B_x|=1$). Exposing $z$ on $Z$
by a linear functional taking distinct values on $F$ and listing $F$ in
decreasing order shows that the $i$-th sum at $z$ has multiplicity at
most $i$; in particular $p_z\ge 1$, and $p_z=1$ forces at least one
output of multiplicity $2$ at $z$. Partition $Z=A\sqcup W$ where
$A=\{z:p_z=1\}$ ($u=|A|$) and $W=\{z:p_z\ge 2\}$ ($w=|W|$).

Group $A$ by the input $f\in F$ producing its unique private output.
\emph{Each group admits a single illuminating direction.} Indeed, for
$z$ in the group of $f$, every functional strictly maximizing at $z$ on
$Z$ and generic on $F$ maximizes on $F$ at $f$; by perturbation, every
functional weakly maximizing at $z$ on $Z$ also maximizes on $F$ at $f$.
Let $b=\frac{1}{6}\sum_{g\in F} g$ be the centroid of $F$. For any
outward unit normal $h$ to $K$ at $z$, $h(b-f)\le 0$, strictly unless
$h$ annihilates $\lin(F-F)$ (hence is constant on $Z$). Fixing $a\in U$
and $z_0\in Z$, every exceptional $h$ satisfies $h(a-z_0)<0$, so by
compactness of the union of the finitely many sets of unit outward
normals in the group, $b-f+\varepsilon(a-z_0)$ has strictly negative
pairing with all of them for sufficiently small $\varepsilon>0$ and
illuminates the entire group. Consequently,
\begin{equation}\label{eq:t-le-6}
  t := m - w \le 6.
\end{equation}

Call a shared output \emph{pure} if $B_x\subseteq A$, let $P$ count pure
outputs, and let $r$ be the maximum number of pure outputs with pairwise
disjoint label sets. Drop one private output per label of $Z$, a second
private output per label of $W$, and $r$ disjoint pure outputs. Every
label retains at least $4$ outputs; trimming each to $4$ yields a linear
$4$-uniform hypergraph with $n$ edges and at most $s-n-w-r$ vertices. By
Henning--Yeo~\cite[Theorem~7]{HenningYeo2018}, its
transversal number is at most $(s-w-r)/5$, so $5m\le s-w-r$, giving
$t\ge D+r\ge 1$. (We record this lower bound for its own interest. The rest
of the proof uses only $t\le 6$ and $D\ge 1$.)

Deleting any shared $B_x$ ($|B_x|\ge 2$) lowers $m$ by at most $1$
(since $p-x$ illuminates $B_x$), so by minimality of $Z$ it removes at
most $6-D\le 5$ outputs; because $x$ is shared, $x$ is distinct from all
private outputs on $B_x$, giving
\begin{equation}\label{eq:bx-bound}
  1 + \sum_{z\in B_x} p_z \le 5.
\end{equation}
Hence $|B_x|\le 4$, every $B_x$ meeting $W$ twice is a double on $W$,
every $B_x$ meeting $W$ once has at most two labels in $A$, and
$p_z\le 3$ (since $z$ has a neighbor by connectedness). Let $C$ count
doubles on $W$ and $e=\sum_{z\in W}(p_z-2)\ge 0$. Removing $F+W$
(of size $6w-C$) leaves the $u$ private outputs of $A$ and $P$ pure
outputs, so $u+P=6t+C-D$. There are $4w-e-2C$ shared outputs with
exactly one label in $W$. Counting incidences between $A$ and shared
outputs with double weight on doubles gives at least $6u$ (each
$z\in A$ has $5$ shared outputs including at least one double), while
each pure output contributes at most $4$ and each $1$-$W$ output
contributes at most $2$:
\[
  6u \le 4P + 2(4w - e - 2C).
\]
Substituting $P=6t+C-D-u$ and $w=u-2t+1-L$ from~\eqref{eq:stehlik-L}
yields
\begin{equation}\label{eq:n-41}
  u \le 4t+4-4L-2D-e, \qquad w \le 2t+5-5L-2D-e, \qquad n \le 6t+9-9L-4D-2e \le 41,
\end{equation}
and $m=w+t\le 3t+5-5L-2D-e\le 21$ (since $t\le 6, D\ge 1$).

Now let $c:F\to\Z/6\Z$ be a bijection preserving all balanced relations
of length $\le 23$. Give each oriented edge $zw$ of the overlap graph
the increment $c(f)-c(g)\bmod 6$ where $z+f=w+g$ (unique by distinct
differences). If every cycle in the overlap graph has zero total
increment modulo $6$, integrating increments from a base vertex assigns
$b_z\in\Z/6\Z$ to each $z\in Z$ so that $b_z+c(f)\bmod 6$ depends only
on the output $z+f$; each $z\in Z$ meets all $6$ color classes, so each
color class has size at least $m$, contradicting $s<6m$.

Hence there exists a shortest cycle of nonzero increment modulo $6$, of
length $\ell$. No two vertices on this cycle can be joined by a path
strictly shorter than both cycle arcs between them (splitting along such
a path would create two shorter closed walks, at least one of nonzero
increment, containing a shorter nonzero simple cycle). In particular,
for $\ell\ge 7$, any vertex outside the cycle has at most $3$ neighbors
on the cycle (any two neighbors lie at cyclic distance $\le 2$, hence in
three consecutive positions). By linearity, each label $z$ on the cycle
has at least $6-p_z$ neighbors in $Z$, at most $2$ on the cycle, so
counting edges between the cycle and $Z$ outside it gives
\[
  3(n-\ell) \ge \sum_{z\text{ on cycle}} (4-p_z) \ge 3\ell - w - e,
\]
whence $6\ell\le 3n+w+e$. By~\eqref{eq:n-41},
$3n+w+e\le (18t+27-27L-12D-6e)+(2t+5-5L-2D-e)+e=20t+32-32L-14D-6e\le 138$
(using $t\le 6, D\ge 1$), so $\ell\le 23$. Summing $z+f=w+g$ around this
cycle produces a balanced relation of length $\ell\le 23$ in $F$ not
preserved by $c$, a contradiction.
\end{proof}

\begin{remark}
In a lattice basis $a,b,c,d$, the six-point set
$F=\{0,a,b,c,d,25a+b-c+d\}$ has primitive balanced relation
$25a+b+d=(25a+b-c+d)+c+25\cdot 0$ of length $27$ with all six
coefficients odd, so it admits no bijection to $\Z/6\Z$ preserving all
relations; yet it satisfies both the length-$23$ criterion above and
Theorem~\ref{thm:rank4-tile} (tiling $\Gamma$ via $T_8^*\subset\Z/48\Z$).
\end{remark}

\subsection{Fifteen local paired-coloring tests for balanced triangles (Proof of Theorem~\ref{thm:finite-inputs}(d)(ii))}

Let $F=\{a_1,a_2,a_3,b_1,b_2,b_3\}\subset U$ have affine dimension $4$,
satisfy~\eqref{eq:balanced-tri} ($a_1+a_2+a_3=b_1+b_2+b_3$), and satisfy
$p-F\subset U$. Note that the balanced relation spans all real affine
relations of $F$, so all nonzero ordered differences in $F$ are distinct.
Let $\Gamma=\langle F-F\rangle$. Splitting $Y$ by $\Gamma$-cosets and
then by connected components of the overlap graph (joining $u\ne v$ when
$(F+u)\cap(F+v)\ne\emptyset$) preserves disjointness of sumsets and
subadditivity of $m$, so we work on a single component $Y_0$ and
independently translate $F$ and $Y_0$ into $\Gamma$ (using original
positions in $K$ for illumination).

\begin{theorem}[Hereditary paired-coloring tests]\label{thm:paired-colors}
In the setting above, $|F+Y_0|\ge 6m(Y_0)$ holds (hereditarily on every
subset of $Y_0$) if at least one of the following fifteen tests succeeds:
\begin{enumerate}
\item[(a)] \emph{Six cross pairings:} pair $a_i$ with $b_i$ ($i=1,2,3$)
  under any of the $6$ bijections between the two triples, set
  $v_i=a_i-b_i$ and $L=\langle v_1,v_2,v_3\rangle$ (rank $2$, with
  $v_1+v_2+v_3=0$). Form the graph on $F+Y_0$ with edges
  $\{y+a_i,y+b_i\}$ ($y\in Y_0, i=1,2,3$). Test: this graph has no odd
  cycle. (In particular, with $\pi:\Gamma\to\Gamma/L$ and
  $c_i=\pi(a_i)=\pi(b_i)$, it suffices that $\pi(Y_0)$ contain no
  translate of $\{-c_1,-c_2,-c_3\}$.)
\item[(b)] \emph{Nine single-cross pairings:} choose one of the $9$
  partitions $\{a_1,a_2\},\{b_1,b_2\},\{a_3,b_3\}$ (after relabeling
  each triple), shift $F$ by $-a_1$ so that $0\in\{a_1,a_2\}$, let
  $L=\langle a_1-a_2,b_1-b_2,a_3-b_3\rangle$ (rank $3$), and identify
  $\Gamma/L\cong\Z\oplus\Z/2\Z$ so the images of the three shifted pairs
  are $(0,0),(0,1),(1,0)$. Let $R\subset\Z\oplus\Z/2\Z$ be the image of
  $Y_0$ (a condition invariant under translating $Y_0$). Test: there is
  no $n\in\Z$ such that $R$ contains both $(n,0)$ and $(n,1)$ together
  with at least one of $(n+1,0),(n+1,1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For any partition of $F$ into three pairs, form the graph on $F+Y_0$
whose edges are the translates of the three pairs by every $y\in Y_0$.
If we can (1)~3-color $F+Y_0$ so that both endpoints of every edge get
the same color and every $y\in Y_0$ sees all three colors, and
(2)~properly 2-color each monochromatic subgraph, then the resulting
$6$ colors occur once each at every $y\in Y_0$, so each color class has
size at least $m(Y_0)$ (using the common light $p-x$ at each output $x$),
giving $|F+Y_0|\ge 6m(Y_0)$ hereditarily on every subset of $Y_0$.

(a) For a cross pairing $\{a_i,b_i\}$, $\Gamma$ is presented as the
zero-sum subgroup of $\Z^6$ modulo the single primitive relation
$(1,1,1,-1,-1,-1)$. Assigning both $a_i$ and $b_i$ the color
$i-1\pmod 3$ gives equal sums on both sides of the relation, hence
extends affinely to a well-defined $3$-coloring of $\Gamma$ fulfilling
step~(1). Every edge lies in a single $L$-coset and is monochromatic.
Absence of odd cycles makes the graph bipartite, fulfilling step~(2).
For the simpler quotient test, an edge of direction $v_i$ in the output
$L$-coset $q\in\Gamma/L$ requires $q-c_i\in\pi(Y_0)$; if $\pi(Y_0)$
contains no translate of $\{-c_1,-c_2,-c_3\}$, then every output
$L$-coset misses at least one direction $v_i$, and the remaining two
directions form a $\Z$-basis of $L$ whose coordinate-sum parity gives
step~(2).

(b) For a single-cross pairing $\{a_1,a_2\},\{b_1,b_2\},\{a_3,b_3\}$,
the three pair differences $a_1-a_2$, $b_1-b_2$, $a_3-b_3$ are linearly
independent (no nonzero multiple of $(1,1,1,-1,-1,-1)$ has opposite
entries on $\{a_1,a_2\}$), so coordinate-sum parity in this basis of $L$
automatically fulfills step~(2) on every $L$-coset. After translating $F$ by $-a_1$ so that $0\in\{a_1,a_2\}$, collapsing
the three pairs to $X,Y_0',Z_0'$ (with $X$ at the origin) sets the three
pair differences to zero in the presentation of $\Gamma$, leaving generators
$Y_0'-X$ and $Z_0'-X$ with sole relation $2(Y_0'-X)=0$; hence
$\Gamma/L\cong\Z\oplus\Z/2\Z$ with pair images $(0,0),(0,1),(1,0)$.
Assigning one color to each element of $\Gamma/L$ fulfills step~(1)
provided that for every $(n,e)\in R$, the three positions
$(n,0),(n,1),(n+1,e)$ receive distinct colors. Proceeding through the
finite range of occupied levels $n\in\Z$ in increasing order: whenever
level $n$ is occupied, choose two distinct colors for $(n,0),(n,1)$
respecting the at most one color prescribed from level $n-1$ (if level
$n-1$ was doubly occupied, the hypothesis forbids level $n$ from being
occupied!), and assign the remaining third color to $(n+1,e)$ for each
$(n,e)\in R$. Since level $n+1$ is nonempty only when at most one of
$(n,0),(n,1)$ lies in $R$, at most one color is prescribed at level
$n+1$. This completes step~(1).
\end{proof}

\begin{remark}
In $\R^4$, let $a_1,a_2,a_3$ be unit vectors at $0^\circ,120^\circ,240^\circ$
in one Euclidean plane and $b_1,b_2,b_3$ the same in an orthogonal plane,
set $v_i=a_i-b_i$, $K=\frac{4}{3}\conv(F\cup(-F))$, and take
$z_1=(v_1-v_3)/3$, $z_2=(v_2-v_1)/3$, $z_3=(v_3-v_2)/3\in\bd K$ (each
difference $a_i-a_j$ or $b_i-b_j$ has gauge $2$ with respect to its
regular hexagon $\conv(\pm a_1,\pm a_2,\pm a_3)$ or
$\conv(\pm b_1,\pm b_2,\pm b_3)$, so the gauge of $z_k$ in
$\conv(F\cup(-F))$ is $2/3+2/3=4/3$; moreover $z_1-z_2=v_1$ and
cyclically since $v_1+v_2+v_3=0$). The
length-$23$ residue test of Theorem~\ref{thm:finite-inputs}(d)(i) fails
on $\{z_1,z_2,z_3\}$ (its cycle increments sum to the odd difference of
the two triple sums), whereas after translation all three labels lie in
$L$ for the cross pairing $a_i\leftrightarrow b_i$, so the quotient test
of Theorem~\ref{thm:paired-colors}(a) succeeds immediately.
\end{remark}

\section{Six-point lattice sections and equality obstructions}\label{sec:lattice-six}

We now prove the two standalone six-input bounds and all three parts of
Theorem~\ref{thm:lattice-six}. As in Section~\ref{sec:local}, for a finite set $Z$ of
labels and an output $x\in F+Z$ let $B_x=\{z\in Z:x-z\in F\}$ be the set of labels at
$x$. The number $|B_x|$ is the multiplicity of $x$. The output is \emph{private} if
$|B_x|=1$ and \emph{shared} otherwise, and $p_z$ denotes the number of private outputs
in $F+z$.

\subsection{Forty-eight sums give eight lights}

\begin{proposition}\label{prop:48-8}
Let $K\subset\R^d$ be a convex body with interior $U$, let $Y\subset\bd K$
be finite, and let $F\subset U$ have $|F|=6$ with $p-F\subset U$. Then
\[
  |F+Y| \le 48 \implies m(Y) \le 8.
\]
\end{proposition}

\begin{proof}
Reduce any nonempty label family by passing to a smallest subset
preserving $m$, and whenever its overlap graph (joining labels sharing a
sum in $F+Y$) is disconnected, separating into connected components and
repeating. This terminates in pieces $Z_1,\dots,Z_k$ with disjoint
sumsets $F+Z_i$ and $\sum_{i=1}^k m(Z_i)\ge m(Y)$, where each $Z_i$ is
critical for illumination and has connected overlap graph.

In one piece $Z$, set $n=|Z|$, $h=m(Z)$, $s=|F+Z|$, and $q=s-5h$.
Stehl\'ik's theorem~\cite{Stehlik2006} (applied as in
Section~\ref{sec:local}) gives $n\ge 2h-1$. For each $f\in F$, let $P_f$
count labels $z\in Z$ whose sum $f+z$ is private ($|B_{f+z}|=1$).
Applying Theorem~\ref{thm:finite-inputs}(b) to the $5$-point set
$F\setminus\{f\}$ gives
\[
  P_f = s - |(F\setminus\{f\})+Z| \le s - 5h = q.
\]
Every $z\in Z$ is a vertex of $\conv(Z)$ and has at least one private
sum, so $6q\ge\sum_{f\in F} P_f\ge n\ge 2h-1$, whence
$q\ge\lceil h/3\rceil$.

Let $H=\sum_{i=1}^k h_i\ge m(Y)$. If $m(Y)\ge 9$, summing gives
$|F+Y|\ge\sum_i(5h_i+\lceil h_i/3\rceil)\ge 5H+\lceil H/3\rceil\ge 48$.
Under $|F+Y|\le 48$, equality must hold with $H=m(Y)=9$ and
$q_i=h_i/3$ on every piece (so $3\mid h_i$).

We exclude pieces with $h=3,q=1$ and $h=9,q=3$. First suppose a piece
has $h=3,q=1$, so $s=16$, $n\in\{5,6\}$, and $P_f\le 1$ for every
$f\in F$. If $Z$ has an incompatible pair $q_1,q_2$, the reserved-pair
and first-missed-label argument of Section~\ref{sec:tilings} (which
needs only $h\ge 3$) gives $s\ge 3\cdot 6=18$, contradiction. Thus every
pair in $Z$ is compatible. Let $B=\sum_{x}\binom{d_x}{2}$; as in
\eqref{eq:planar-3s}, $3s\ge 13n-B$. Draw $b\to a$ at $f\in F$ whenever
$a\ne b\in Z$ and $f+a-b\in F$ (so $f-b$ illuminates $b$ and all its
heads, and $2B$ equals the total number of arrows). For $n=5$, no three
labels share a light (else the other two share a second light), so at
most $5$ arrows occur per $f\in F$, giving $B\le 15$ and $3s\ge 50>48$,
impossible. For $n=6$, no four labels share a light (else the other two
give $h\le 2$), and every $f\in F$ must be a vertex of $\conv(F)$ (each
of the $6$ vertices of $\conv(Z)$ yields a private sum at a vertex of
$\conv(F)$ by generic exposure, and $P_f\le 1$ forces all $6$ inputs to
be used). At each $f\in F$, exposing $f$ on $F$ generically on $Z$
orders $Z$ so all arrows decrease the linear functional, capping the
outdegrees in decreasing order by $2,2,2,2,1,0$ (sum $\le 9$); hence
$2B\le 54$, $B\le 27$, and $3s\ge 78-27=51>48$, impossible.

The only remaining partition of $9$ is a single piece with $h=9,q=3$.
Here $n\ge 17$ and $\sum_{f\in F} P_f\le 18$, so at most one label of $Z$
has more than one private sum. Grouping all single-private labels by
their private input (as in Section~\ref{sec:local}, using connectedness
of the overlap graph to keep $Z$ in a translate of $\lin(F-F)$) covers
them with at most $6$ lights, and one extra light covers the sole
exceptional label, giving $h\le 7<9$, a contradiction.
\end{proof}

\subsection{The linear-overlap bound \texorpdfstring{$3|F+Y|>17m(Y)$}{3|F+Y| > 17 m(Y)}}

\begin{proposition}\label{prop:17-3}
Let $K\subset\R^d$ be a convex body with interior $U$, let $Y\subset\bd K$
be nonempty and finite, and let $F\subset U$ have $|F|=6$ with
$p-F\subset U$. Suppose $|(F+y)\cap(F+z)|\le 1$ for all distinct
$y,z\in Y$ (in particular, whenever all nonzero ordered differences in
$F$ are distinct). Then
\[
  3|F+Y| > 17\,m(Y).
\]
\end{proposition}

\begin{proof}
For any nonempty finite label family $Z\subset\bd K$, set $n=|Z|$,
$s=|F+Z|$, $h=m(Z)$, $R=3s-17h$, and $L=n-2h+1$. Notice that for any
subfamily in convex position (such as an inclusion-minimal failing
family, where every label is critical and hence a vertex of the convex
hull, or any subset thereof), reducing to critical connected-overlap
pieces $Z_1,\dots,Z_c$ (discarding $b$ labels, with $H=\sum h_i$)
satisfies $L_i\ge 0$ (by Stehl\'ik's theorem~\cite{Stehlik2006})
and
\begin{equation}\label{eq:reduce-R}
  H \ge h, \qquad c \ge 2H - n + b, \qquad s \ge \sum_{i=1}^c s_i + b, \qquad R \ge \sum_{i=1}^c R_i + 3b + 17(H-h),
\end{equation}
because $\sum n_i=n-b$, the pieces have disjoint sumsets, and each
discarded label had a distinct private sum before discarding.

We first bound small critical connected pieces (where $B=\sum\binom{|B_x|}{2}\le\binom{n}{2}$
by linearity). Counting collisions directly, applying
$\binom{d}{2}\ge 2d-3$ with surplus $1$ at $d=1$, and summing reciprocal
multiplicities in the generic exposing order
($1+\frac{1}{2}+\frac{1}{3}+\frac{1}{4}+\frac{1}{5}+\frac{1}{6}=\frac{49}{20}$)
give
\[
  s \ge 6n-B, \qquad 3s \ge 13n-B, \qquad s \ge \tfrac{49}{20}n.
\]
Clearly $h=1\implies n=1,s=6,R=1$. Next:
\begin{itemize}
\item $h=2\implies s\ge 15, R\ge 11$: if $s\le 14$, then $3\le n\le 5$
  (from $s\ge \frac{49}{20}n$ and $L\ge 0$), contradicting
  $s\ge 6n-\binom{n}{2}$.
\item $h=3\implies s\ge 20, R\ge 9$: if $s\le 19$, then $5\le n\le 7$,
  contradicting $s\ge 6n-\binom{n}{2}$ (which is $20,21,21$).
\item $h=4\implies s\ge 25, R\ge 7$: if $s\le 24$, then $7\le n\le 9$;
  $3s\ge 13n-\binom{n}{2}$ gives $76,81$ for $n=8,9$ (excluded). At
  $n=7$, $B\ge 91-72=19$, so at most $2$ pairs of labels fail to share a
  sum. Some sum must have multiplicity $\ge 3$ (otherwise each label has
  $\ge 1$ private sum and $\le 5$ doubles, giving $s\ge 7n/2=24.5$).
  Lighting $3$ labels at that sum leaves $4$ labels missing at most $2$
  edges of $K_4$, which still contains a perfect matching (as $K_4$
  decomposes into $3$ edge-disjoint perfect matchings), giving $h\le 3$,
  contradiction.
\item $h=5,n=9\implies s\ge 30, R\ge 5$: if $s\le 29$, delete any
  $B_x$ of size $a\ge 3$. Then $h$ drops to $4$ and at least $a+1$ sums
  vanish, leaving at most $28-a$ sums on $9-a\le 6$ labels. By
  \eqref{eq:reduce-R}, reducing this remainder gives $H\ge 4$; no piece
  has $h_i=4$ (needs $\ge 7$ labels), and any piece with $h_i\in\{2,3\}$
  has $s_i\ge 6h_i+2$, so $s'\le 25$ forces four singleton pieces
  ($s_i=6$, total $24$) and at most one discarded label ($b\le 1$).
  For $a=3$ six labels remain ($n'=6>4+1$, impossible); for $a=4$ five
  labels remain with $s'\le 24$ ($b=0,n'=5>4$, impossible); for $a\ge 5$,
  $s'\le 23<24$, impossible. Thus all multiplicities are $\le 2$,
  contradicting $s\ge 7n/2=31.5$.
\end{itemize}

Now let $Z$ be a smallest failure of $3s>17h$, so $R\le 0$. By
\eqref{eq:reduce-R}, $Z$ is a critical connected piece, and the small
cases above force $h\ge 5$. Set $D=6h-s\ge\lceil h/3\rceil$. Deleting
any shared $B_x$ of size $a\ge 2$ leaves $h-1$ lights and (since the
nonempty remainder satisfies $3s'>17(h-1)$) removes at most $5$ sums
($3\cdot 5=15<17$, while $3\cdot 6=18>17$), so $1+\sum_{z\in B_x} p_z\le 5$
as in~\eqref{eq:bx-bound}. Partition $Z=A\sqcup W$ ($p_z=1$ vs.\
$p_z\ge 2$), with $u=|A|,w=|W|,e=\sum_W(p_z-2),t=h-w\le\min(h,6)$ (by
single-private grouping as in Section~\ref{sec:local}). As in Section~\ref{sec:local}, let $C$ be the number of
outputs of multiplicity two with both labels in $W$, and $P$ the number of shared
outputs with all labels in $A$. The exact same
incidence inequality $6u\le 4P+2(4w-e-2C)$ and $u+P=6t+C-D$ with
$u=h+t-1+L$ yield
\begin{equation}\label{eq:5L}
  5L \le 3t + 5 - h - 2D - e,
\end{equation}
which forces $L\le 2$ (for $h\le 6$, the right side is $\le 2h+5-2h/3\le 13$;
for $h\ge 6$, $\le 23-5h/3\le 13$), with $h\le 7$ when $L=2$ and
$h\le 10$ when $L=1$.

Let $N_4$ count sums of multiplicity $4$ (necessarily all in $A$).
Summing reciprocal multiplicities: each $z\in A$ has at least one
private sum and one double, so contributes at least
$1+\frac{1}{2}+\frac{4}{3}=\frac{17}{6}$, less $\frac{1}{12}$ per
occurrence in a $4$-fold sum; each $z\in W$ has at least two privates
and no $4$-fold sums, contributing at least $2+\frac{4}{3}=\frac{10}{3}$.
Thus $s\ge\frac{17}{6}u+\frac{10}{3}w-\frac{1}{3}N_4$, and substituting
$u+w=2h-1+L$ gives
\begin{equation}\label{eq:2R-N4}
  2R \ge 17(L-1) + 3w - 2N_4.
\end{equation}
We use the following observation several times. Delete a shared $B_x$ of size
$a\ge 2$, and let $k$ be the number of sums that disappear. These include $x$ and
at least one private sum of each label of $B_x$, so $k\ge a+1\ge 3$. Since $Z$ is
critical and one direction illuminates $B_x$, the remainder needs exactly
$h'=h-1$ directions, and its value of $R$ is
\[
  R' = 3(s-k)-17(h-1) = R+17-3k \le 17-3k \le 8.
\]
Reduce the remainder as in~\eqref{eq:reduce-R}. Every piece has $R_i\ge 1$ by the
minimality of $Z$, and $R_i\equiv h_i\pmod 3$. If $H>h'$, then~\eqref{eq:reduce-R} would
give $R'\ge 17(H-h')\ge 17$, which is impossible. Hence $H=h-1$, and the number of
pieces is $c\ge a-1-L$.

\emph{Step 1: $N_4=0$.} Suppose a $4$-fold sum $x$ exists, and delete $B_x$. This removes
$k=5$ sums ($x$ itself and $4$ privates), so $R'\le 2$ and $c\ge 3-L$.
\begin{itemize}
\item $L=0$: $c\ge 3$ pieces contradict $R'\le 2$.
\item $L=1$: $c\ge 2$ forces $c=2$, $b=0$, $R_1=R_2=1$, $R=0$, and
  $3\mid h$, so $h\in\{6,9\}$ by~\eqref{eq:5L}. Then $h_1+h_2=h-1\in\{5,8\}$
  with $h_i\equiv 1\pmod 3$, and $h_i\ne 4$ because $h_i=4$ has $R_i\ge 7$.
  For $h=6$ the only possibility $\{1,4\}$ is excluded. For $h=9$ only
  $\{1,7\}$ remains, so one piece is
  a singleton, isolated after deleting $B_x$. Its $\ge 3$ original
  neighbors all lie in $B_x$, so it lies in $W$ (members of $A$ have
  $\ge 5$ neighbors) and cannot witness two distinct $4$-fold sums (by
  linearity, two $4$-fold sums share at most $1$ label). Thus
  $N_4\le w$, and~\eqref{eq:2R-N4} gives $2R\ge w>0$, impossible.
\item $L=2$: $h\in\{5,6,7\}$. At $h=5$, $n=11, s\le 28$ contradict
  $3s\ge 13n-\binom{n}{2}=88$. At $h\in\{6,7\}$, $R'\le 2$ gives $b=0$
  and $H=h-1\in\{5,6\}$ in $c\in\{1,2\}$ pieces: $H=6$ forces
  $3\mid R'>0$ (impossible for $R'\le 2$); $H=5$ with $c=2$ forces $R_1=R_2=1$ and hence $h_i\equiv 1\pmod 3$, which
  excludes $(2,3)$ and leaves $(h_1,h_2)=(1,4)$ (violating $R_2\ge 7$), and $c=1$ gives $h'=5,n'=9$
  (violating $R'\ge 5$).
\end{itemize}

\emph{Step 2: finish with $N_4=0$.}
Equation~\eqref{eq:2R-N4} immediately excludes $L=2$. If $L=1$,
\eqref{eq:2R-N4} forces $R=w=0$, so $h=t\le 6$, $3\mid h$ gives $h=6$,
$n=12$, and equality in~\eqref{eq:2R-N4} forces every label to have $1$
private, $1$ double, and $4$ triples (degree $9$ in the overlap graph).
There are $16$ triples, and by linearity at most $1+3\cdot 3=10$ meet
any fixed triple (counting itself). Pick $2$ disjoint triples; the
remaining $6$ labels induce minimum degree $\ge 9-6=3$, so have a
perfect matching (in a maximum matching missing two vertices, those two
have neighbors only among the $\le 2$ matched pairs, with at most $2$
incidences per pair to avoid an augmenting path, giving $\le 4<6$).
Thus $2$ triples and $3$ pairs give $h\le 5$, contradiction.

Thus $L=0$, and~\eqref{eq:2R-N4} gives $w\le 5$, hence $h=w+t\le 11$.
Any triple meeting $W$ removes $k=5$ sums, leaving $R'\le 2$ and
$c\ge 2$, forcing $c=2, b=0, R_1=R_2=1, h\in\{6,9\}$, and an isolated
singleton $z$ whose $\ge 3$ neighbors all lie in the triple. (As in Step~1, $h=6$ is
excluded, and for $h=9$ the pieces need $1$ and $7$ lights.) So $p_z=3$, and $z$
shares a sum $x_1$ with the label of the triple that lies in $W$. This violates
$1+\sum_{y\in B_{x_1}} p_y\le 5$.
Hence all triples lie in $A$; let $N_3$ be their number. Summing multiplicities with the
compulsory double at each member of $A$ gives
$2s=7n+w+e-N_3$ and $3N_3\le 4u$, whence $6s=21n+3w+3e-3N_3\ge 17n+7w+3e$ and
\[
  2R = 6s - 34h \ge -17 + 7w + 3e.
\]
Thus $w\le 2$ and $h\le 8$. Since $N_3=0$ gives $s\ge 7n/2>17h/3$, some
triple exists. Deleting it removes $k\ge 4$ sums, leaving $n'=2h-4$,
$H=h-1$, $R'\le R+5$, and $c\ge 2$ pieces:
\begin{itemize}
\item $h=5$ is already excluded (since $n=9$);
\item $h=6$: $H=5, R'\le 5$; small-piece bounds exclude $h_i\in\{2,3,4\}$,
  forcing $5$ singletons with $b=0$, contradicting $n'=8$;
\item $h=7$: $R\le -2\implies R'\le 3$, $H=6, c\ge 2$ forces
  $(h_1,h_2)=(1,5)$ with $b=0$, so the $5$-light piece has $n_2=9$,
  violating $R_2\ge 5$;
\item $h=8$: $R\le -1$ and $w=h-t\ge 2$ force $w=2,e=0$ (from
  $-17+7w+3e\le -2$). Then $H=7, R'\le 4, c\ge 2$: counts $2,3,4$ are
  excluded, forcing at least one singleton and $b=0$ (since $c\ge 2$ and
  $b\ge 1$ would give $R'\ge 5$), so an isolated label had at most $3$
  original neighbors, whereas $e=0$ means every label has $p_z\le 2$ and
  hence $\ge 4$ neighbors by linearity.
\end{itemize}
This contradiction completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:lattice-six}}

\begin{proof}[Proof of Theorem~\ref{thm:lattice-six}]
(a) For $M\le 5$, Theorem~\ref{thm:finite-inputs}(b) and
Lemma~\ref{lem:tile-doubling}(b) give $m(Y)\le 2^r$. Let $M=6$ and let
$F=(t+\Lambda)\cap U$ be a maximal section with $p-F\subset U$. Let
$E=\lin(F-F)$ have dimension $j\le 5$. If $j=5$, $F$ is affinely
independent and Lemma~\ref{lem:tile-doubling}(a),(b),(c) gives $m(Y)\le 2^r$.
If $j=4$ and $F$ has a repeated nonzero ordered difference, equating two
occurrences gives an arithmetic triple or parallelogram: translating to
$0$ gives $\{0,v,2v,a,b,c\}$ (map $(v,a,b,c)\mapsto(1,3,4,5)\bmod 6$) or
$\{0,u,v,u+v,a,b\}$ (map $(u,v,a,b)\mapsto(1,2,4,5)\bmod 6$), tiling
$\langle F-F\rangle$ and yielding $m(Y)\le 2^r$ by
Lemma~\ref{lem:tile-doubling}(a),(b).

In all remaining cases ($j\le 3$, or $j=4$ with all nonzero ordered
differences distinct), the subgroup $\Gamma=\Lambda\cap E$ is saturated
of rank $j$, so $\Lambda/\Gamma$ is free of rank $r-j$. Fix a base label $y_0\in Y$ and partition $Y$ into at most $2^{r-j}$
groups according to the residues of $y-y_0$ in $\Lambda/(\Gamma+2\Lambda)$
(keeping the original positions of $Y$ in $\bd K$ for sumsets and
illumination). For each group
$Y'$, $F+Y'$ lies in a single coset of $\Gamma+2\Lambda$, hence meets at
most $2^j$ cosets of $2\Lambda$ within its $\Lambda$-coset; dividing
each coset by $2$ gives $|F+Y'|\le 6\cdot 2^j$. For $j\le 2$,
Theorem~\ref{thm:finite-inputs}(a) gives $m(Y')\le 2^j$; for $j=3$,
$|F+Y'|\le 48$ and Proposition~\ref{prop:48-8} give $m(Y')\le 8=2^3$;
for $j=4$ (distinct differences), $|F+Y'|\le 96$ and
Proposition~\ref{prop:17-3} give $17\,m(Y')<3\cdot 96=288<17\cdot 17$,
so $m(Y')\le 16=2^4$. Summing over the at most $2^{r-j}$ groups gives
$m(Y)\le 2^r\le 2^d$.

(b) For arbitrary Borel probabilities $\mu$ on $U$,
Theorem~\ref{thm:coset-strict}(a) (with $Q=\emptyset$) reduces
$V_\mu(Y)\ge m(Y)$ to verifying $|F+Y|\ge |F|\,m(Y)$ for every nonempty
$F\subset(t+\Lambda)\cap U$. This holds by
Theorem~\ref{thm:finite-inputs}(b) when $K$ is centrally symmetric and
$M\le 5$, and by Theorem~\ref{thm:finite-inputs}(a) without symmetry
when $M\le 3$ or when $M\le 6$ and every open section is planar.

Now assume $K$ is centrally symmetric, $M\le 5$, and $m(Y)=2^d$. Then
$r=d$ by~(a). Replace $Y$ by $Z=\vertset(\conv Y)$, preserving $m(Z)=2^d$, and fix
$z_0\in Z$. For every maximizing $t$ ($N(t)=M$), setting
$F=(t+\Lambda)\cap U$, Theorem~\ref{thm:finite-inputs}(b) and
Lemma~\ref{lem:tile-doubling}(b) give equality throughout
\[
  M\cdot 2^d = M\,m(Z) \le |F+Z| \le \sum_{a\in\Lambda/2\Lambda} N\Bigl(\frac{t+z_0+a}{2}\Bigr) \le 2^d M.
\]
Hence every preimage $(t+z_0+a)/2$ of a maximizing coset under
$x\mapsto 2x-z_0$ on $\R^d/\Lambda$ is also maximizing. The iterated
preimages are dense in $\R^d/\Lambda$, and $N$ is locally constant off
the null image of $\bd K$, so $N(t)=M$ for almost every $t\in\R^d$.
Integrating over a fundamental domain of $\Lambda$ gives
$\vol(K)=M\,\covol(\Lambda)$. Moreover, for every maximizing $t$,
$F+Z=(t+z_0+\Lambda)\cap 2U$; since these cosets cover almost all of
$2U$ and $K+Z$ is closed, $K+Z=2K$. Every extreme point $x$ of $K$
satisfies $2x\in K+Z$, forcing $x\in Z$; hence $\conv(Z)=K$, so $K$ is a
polytope with $Z=\vertset(K)\subseteq Y$. So after translating one vertex to $0$, $K$ is
a centrally symmetric lattice $d$-polytope of normalized lattice volume
$V(K)=M\le 5$ satisfying $K+\vertset(K)=2K$ (hence no triangular
$2$-face, as a triangle fails $K+\vertset(K)=2K$ at twice its
barycenter). Since $I(K)=m(Z)=2^d$ and $V(K)\le 5<6$,
Theorem~\ref{thm:small-vol-illum}(a) forces $K$ to be a parallelotope,
with $\vertset(K)\subseteq Z\subseteq Y$. Conversely, any parallelotope
with $\vertset(K)\subseteq Y$ attains $m(Y)=2^d$.

(c) Let $K$ be centrally symmetric (say about $o$), $M=6$, $m(Y)=2^d$
(so $r=d$), and let $Z\subseteq Y$ be a critical subset with $m(Z)=2^d$.
Every compatibility component $C$ of $Z$ is critical (by additivity of
$m$ over compatibility components). We first prove a strict small-input
bound: for any nontrivial compatibility component $C$ ($h=m(C)\ge 2$,
$n=|C|\ge 2h-1$ by Stehl\'ik~\cite{Stehlik2006}) and any
$S\subset U$ of size $k\in\{1,2,3\}$,
\begin{equation}\label{eq:strict-3}
  |S+C| > kh.
\end{equation}
Indeed, exposing each $z\in C$ generically on $S$ and summing reciprocal
multiplicities gives $|S+C|\ge n\sum_{i=1}^k 1/i$. For $k=1$,
$n\ge 2h-1>h$; for $k=2$, $\frac{3}{2}n\ge 3h-\frac{3}{2}>2h$; for
$k=3$, $|S+C|\ge\frac{11}{6}n$, which exceeds $3h$ whenever $h\ge 3$
(since $\frac{11}{6}(2h-1)>3h$) and whenever $h=2,n\ge 4$ (since
$\frac{11}{6}n\ge\frac{44}{6}>6=3h$), leaving only $h=2,n=3$. When
$k=3,h=2,n=3$, $C$ is a noncollinear triple (if collinear, $h=2$ means
two endpoints are antipodal and a third point in between is redundant by
criticality). If $S$ is collinear, splitting $C$ over parallel lines
gives at most $2$ points of $C$ on one line (two distinct translates of
$S$ have union $\ge 4$, plus $3$ on the other line gives $\ge 7$). If
$S$ is noncollinear, distinct translates of $S$ meet in at most $1$
point; for $|S+C|\le 6$, all three pairwise intersections must be
nonempty and the triple intersection empty, forcing all three chord
vectors of $C$ up to sign to occur as differences of $S$. Matching one oriented chord
$0\to a$ leaves $S=\{0,a,b\}$ and forces $C$ to be a translate of $S$
(illuminated by one light, contradicting $h=2$) or of $\{0,a,a-b\}$
(for which all three translates of $S$ meet at $a$, contradiction).
This proves~\eqref{eq:strict-3}.

\emph{Proof of~(i).} Split $F$ by cosets of $\Gamma_C$; distinct parts
give disjoint sums with $C$. If there are at least two parts, each has
size at most $5$ and a smallest part has size at most $3$; applying
Theorem~\ref{thm:finite-inputs}(b) to every part and~\eqref{eq:strict-3}
to the smallest part gives $|F+C|>6m(C)$. Different compatibility
components have disjoint sums with $F$ (a shared output $x$ provides
the common light $2o-x$), so $|F+Z|<6m(Z)$ forces $|F+C|<6m(C)$ on some
nontrivial component $C$, which therefore satisfies
$\Gamma_F\subseteq\Gamma_C$.

\emph{Proof of~(ii).} For any good maximal $G$,
$6\cdot 2^d=6m(Z)\le |G+Z|\le 6\cdot 2^d$ by Lemma~\ref{lem:tile-doubling}(b),
so equality holds on every compatibility component, giving
$\Gamma_G\subseteq\Gamma_C$ for every nontrivial component $C$ by~(i).
Conversely, partitioning $Z$ by $\Gamma_G$-cosets into parts $B$ yields
disjoint sums with $G$ and
\[
  6m(Z) = |G+Z| = \sum_B |G+B| \ge 6\sum_B m(B) \ge 6m(Z),
\]
so every part $B$ has equality $|G+B|=6m(B)$ and is critical: deleting
any $z\in B$ removes at least one private sum while keeping
$|G+(B\setminus\{z\})|\ge 6m(B\setminus\{z\})$ by goodness, forcing
$m(B\setminus\{z\})=m(B)-1$. If two points in different parts $B_1,B_2$
were compatible, deleting both endpoints and adding one common light
would give $m(Z)\le\sum_B m(B)-1$, contradicting the displayed equality.
Hence every compatibility component $C$ lies in a single $\Gamma_G$-coset,
so $\Gamma_C\subseteq\Gamma_G$; for every nontrivial component $C$ this
gives $\Gamma_C=\Gamma_G$. Finally, if both a good maximal $G$ and a
nontrivial component exist and some maximal $F$ had
$\Gamma_F\nsubseteq\Gamma_G$, then $\Gamma_F\nsubseteq\Gamma_{C'}$ for
every nontrivial component $C'$ (by $\Gamma_{C'}=\Gamma_G$), so~(i)
would give $|F+C'|>6m(C')$ on every nontrivial component $C'$ (and
$|F+C'|=6=6m(C')$ on every singleton component $C'$), yielding
$|F+Z|>6m(Z)=6\cdot 2^d$, contradicting $|F+Z|\le 6\cdot 2^d$.

\emph{Proof of~(iii).} If every maximal section $F$ satisfies
$|F+Z|\ge 6m(Z)$, the exact same iterated-preimage argument as in~(b)
makes $K$ (after translation) a centrally symmetric lattice $d$-polytope
without triangular $2$-faces of volume $V(K)=6$, so
Theorem~\ref{thm:small-vol-illum}(a) forces $K$ to be a parallelotope
with $\vertset(K)\subseteq Y$. Otherwise some maximal $F$ has
$|F+Z|<6m(Z)$. By Theorem~\ref{thm:finite-inputs}(a),(c), $F$ cannot
have affine dimension $\le 2$, $5$, or $4$ outside balanced triangles,
so $F$ has affine dimension $3$ or is balanced triangles of affine
dimension $4$. By~(i), some nontrivial component $C$ satisfies
$\Gamma_F\subseteq\Gamma_C$, so $\operatorname{rank}(\Gamma_C)\ge 3$,
and for any $f_0\in F$ the open $\Gamma_C$-section
$(f_0+\Gamma_C)\cap U$ contains $F$ and lies in $(f_0+\Lambda)\cap U$,
hence has size $6$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}